\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[final,expansion=false]{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Local Alexander multiplicities, lifted linking forms, and knots of algebraic order four},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\CTOP}{\mathcal{C}_{\mathrm{TOP}}}
\newcommand{\CDIFF}{\mathcal{C}_{\mathrm{DIFF}}}
\newcommand{\Alg}{\mathcal{G}}
\newcommand{\WittLift}{\mathcal{W}}
\newcommand{\QZ}{\mathbb{Q}/\mathbb{Z}}
\newcommand{\gc}{g_{\mathrm{c}}}
\newcommand{\sgc}{\widehat{g}_{\mathrm{c}}}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Bil}{Bil}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\PD}{PD}
\DeclareMathOperator{\rk}{rank}

\title[Local Alexander multiplicities and algebraic order four]{Local Alexander multiplicities, lifted linking forms,\\ and knots of algebraic order four}
\author{Fereydoun Memarzanjany}
\date{1 January 2027}

\begin{document}

\begin{abstract}
Let $p$ be a prime congruent to $3$ modulo $4$. Consider a monic irreducible reciprocal noncyclotomic polynomial $\delta\in\Q_p[t]$ taking a $p$-adic unit value at $1$ and a value of odd positive valuation at $-1$. We construct an integer-valued homomorphism on locally flat knot concordance using twisted signature defects on $2p^j$-fold cyclic covers of zero surgery. Its value has the parity of the multiplicity of $\delta$ in the Alexander polynomial and is bounded in absolute value by that multiplicity. Every knot of exact algebraic order four has such a local factor of odd multiplicity, hence has infinite concordance order. This proves both Livingston--Naik conjectures on algebraic order four. We also compute the stable concordance genus of $7_7$ as two and construct determinant-parity homomorphisms using lifted linking forms on double covers and correction terms of rational homology spheres of odd order.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\CTOP$ denote the group of oriented knots in $S^3$ modulo topologically locally flat concordance in $S^3\times[0,1]$ (thus $K$ and $J$ represent the same class if $K\#(-J)$ bounds a properly embedded locally flat disk in $B^4$, where $-J$ denotes the reversed mirror), and let $\CDIFF$ denote the smooth concordance group, equipped with the natural forgetful homomorphism $\CDIFF\to\CTOP$. An integral Seifert form is a square matrix $V$ with $V-V^T$ unimodular. It is metabolic if it vanishes on a direct summand of half rank. In Levine's group $\Alg$ two forms $V,V'$ are identified if $V\oplus(-V')$ is metabolic, with addition by direct sum. The Seifert form gives a surjection in both categories. We use the classical classification~\cite[Sections~23--24]{Levine1969b} and the concordance maps~\cite{Levine1969a,LN2001}, giving
\[
  \Alg \;\cong\; \Z^\infty \oplus (\Z/2)^\infty \oplus (\Z/4)^\infty.
\]
Negative amphichiral knots represent elements of order at most two in $\CDIFF$ and $\CTOP$. Whether either concordance group contains any nonzero element of finite order other than two remains a central open problem in low-dimensional topology~\cite[Problem~1.38(a) for the smooth question]{BKR2026}. To test whether four-torsion in $\Alg$ can lift to finite-order classes in knot concordance, Livingston and Naik formulated two conjectures in 2001.

\begin{conjecture}[{\cite[Conjecture~1.4, p.~162]{LN2001}}]\label{conj:ln-strong}
If a knot $K$ represents an element of exact order four in $\Alg$, then $K$ has infinite order in knot concordance.
\end{conjecture}

\begin{conjecture}[{\cite[Conjecture~1.5, p.~162]{LN2001}}]\label{conj:ln-weak}
There exists a class of exact order four in $\Alg$ that cannot be represented by a knot of concordance order four. In particular, Levine's homomorphism does not split.
\end{conjecture}

In Conjecture~\ref{conj:ln-strong}, ``$4$-torsion'' in the phrasing of~\cite[p.~162]{LN2001} necessarily refers to classes of \emph{exact} order four in $\Alg$ (that is, $4[K]=0$ and $2[K]\neq 0$): classes annihilated by $2$ include the unknot and negative amphichiral knots such as the figure-eight knot $4_1$, which has order two in both $\Alg$ and $\CDIFF$. Knots whose algebraic concordance class has order one or two are not addressed by Conjecture~\ref{conj:ln-strong}.

Write $\Sigma_K$ for the double cover of $S^3$ branched along $K$, whose first integral homology has odd finite order $\det K = |\Delta_K(-1)|$. Livingston and Naik proved that $K$ has infinite order in $\CTOP$ whenever, for some prime $p\equiv 3\pmod{4}$, the $p$-primary part $H_1(\Sigma_K;\Z)_p$ is cyclic of order $p^k$ with $k$ odd~\cite[Theorem~1.2]{LN2001}, extending the case $k=1$ of~\cite[Theorem~0.1]{LN1999}. They noted in~\cite[pp.~162--163]{LN2001} that extending this obstruction to direct sums of cyclic $p$-groups was the missing step toward Conjecture~\ref{conj:ln-weak}, and subsequently ruled out concordance order four when $H_1(\Sigma_K;\Z)_3\cong\Z/3\oplus\Z/3^{2i}$~\cite[Theorem~1.2]{LN2011}.

Even a test of all the parities $v_p(\det K)\bmod 2$ cannot settle Conjecture~\ref{conj:ln-strong} in general: a knot of exact algebraic order four can have square determinant. For instance, in Section~\ref{sec:examples} we exhibit genus-two knots of exact algebraic order four with irreducible quartic Alexander polynomials $f_{a_h}(t)$ ($h\ge 2$) and $\det K = 3^{2h}$; over $\Q_3$, the polynomial $f_{a_h}$ splits into two reciprocal quadratic factors whose values at $-1$ have odd $3$-adic valuations $1$ and $2h-1$, so their parities cancel in $\det K$. To detect individual local factors before taking signatures, one must separate primary components over $\Q_p$.

\subsection*{Main results from cyclic covers of zero surgery}

Throughout, $\Delta_K(t)=\det(tV-V^T)$ denotes the Alexander polynomial of an oriented knot $K$ computed from any Seifert matrix $V$ (well-defined up to multiplication by $\pm t^k$), and $v_p$ denotes the normalized $p$-adic valuation on $\Q_p$ with $v_p(p)=1$.

\begin{definition}\label{def:admissible}
Let $p\equiv 3\pmod{4}$ be a prime, and put $F=\Q_p$ and $\OO=\Z_p$. A monic irreducible polynomial $\delta\in F[t]$ is \emph{$p$-admissible} if
\begin{equation}\label{eq:hyp}
  t^{\deg\delta}\delta(t^{-1})=\delta(t),\qquad
  v_p(\delta(1))=0,\qquad
  v_p(\delta(-1))\in 1+2\Z_{\ge 0},\qquad
  \delta(t)\nmid t^n-1\quad(\forall n\ge 1).
\end{equation}
For any oriented knot $K\subset S^3$, we write $m_{p,\delta}(K):=\ord_\delta\Delta_K\in\Z_{\ge 0}$ for the exact multiplicity of $\delta$ dividing $\Delta_K$ in $F[t]$; no condition is imposed on the complementary factors of $\Delta_K$.
\end{definition}

In Section~\ref{sec:defects} we fix once and for all a complex number $u\in S^1$ transcendental over $\Q$.

\begin{theorem}\label{thm:local-main}
Fix $u\in S^1$ transcendental over $\Q$. For every prime $p\equiv 3\pmod{4}$ and every monic irreducible polynomial $\delta\in\Q_p[t]$ satisfying~\eqref{eq:hyp}, there exists a group homomorphism
\[
  I_{p,\delta}\colon \CTOP \longrightarrow \Z
\]
such that for every oriented knot $K\subset S^3$,
\[
  I_{p,\delta}(K)\equiv m_{p,\delta}(K)\pmod{2}
  \qquad\text{and}\qquad
  |I_{p,\delta}(K)|\le m_{p,\delta}(K).
\]
In particular, if $m_{p,\delta}(K)=1$, then $I_{p,\delta}(K)=\pm 1$.
\end{theorem}

We make no assertion that the homomorphism $I_{p,\delta}$ is independent of the chosen transcendental phase $u\in S^1$; a single fixed choice suffices simultaneously for all knots and all pairs $(p,\delta)$. Combining Theorem~\ref{thm:local-main} with a local-to-global analysis of Seifert forms over number fields and $p$-adic completions (Proposition~\ref{prop:detection}) yields the full resolution of Conjectures~\ref{conj:ln-strong} and~\ref{conj:ln-weak}.

\begin{theorem}\label{thm:order-four}
Every oriented knot $K\subset S^3$ representing an element of exact order four in $\Alg$ admits a prime $p\equiv 3\pmod{4}$ and a monic irreducible factor $\delta\in\Q_p[t]$ satisfying~\eqref{eq:hyp} with $m_{p,\delta}(K)$ odd, and therefore has infinite order in $\CTOP$ and in $\CDIFF$. Consequently, Conjecture~\ref{conj:ln-strong} holds.
\end{theorem}

\begin{corollary}\label{cor:nonsplitting}
For every class $\alpha\in\Alg$ of exact order four, there exists an admissible pair $(p,\delta)$ such that $I_{p,\delta}(K)$ is odd for every knot $K$ representing $\alpha$. In particular, no class of exact order four in $\Alg$ contains a knot of finite concordance order, Conjecture~\ref{conj:ln-weak} holds, and neither $\CTOP\to\Alg$ nor $\CDIFF\to\Alg$ admits a group-theoretic section.
\end{corollary}

Because Theorem~\ref{thm:local-main} retains the deck transformation throughout the Witt reduction and bounds $|I_{p,\delta}(K)|$ from above by $m_{p,\delta}(K)$, it also constrains concordance genus. Recall that the \emph{concordance genus} $\gc(K)$ is the minimum Seifert genus among all knots concordant to $K$, and the \emph{stable concordance genus} is $\sgc(K)=\lim_{n\to\infty}\gc(nK)/n$~\cite{Kearney2014}, defined in either $\CTOP$ or $\CDIFF$.

\begin{corollary}\label{cor:genus-bound}
Let $f_1,\dots,f_r\in\Q[t]$ be pairwise distinct monic irreducible polynomials with $f_k(0)\neq 0$. Suppose that for each $k$ there exist a prime $p_k\equiv 3\pmod{4}$ and a monic irreducible factor $\delta_k\mid f_k$ in $\Q_{p_k}[t]$ satisfying~\eqref{eq:hyp}. Then in both $\CTOP$ and $\CDIFF$,
\begin{equation}\label{eq:genus-bound}
  2\gc(K) \;\ge\; 2\sgc(K) \;\ge\; \sum_{k=1}^r \deg(f_k)\,|I_{p_k,\delta_k}(K)|.
\end{equation}
In particular:
\begin{enumerate}
  \item[\textup{(a)}] For the seven-crossing knot $7_7$, one has $\gc(n\cdot 7_7)=2|n|$ for all $n\in\Z$ and $\sgc(7_7)=2$ in both categories, resolving one of the four low-crossing stable values left undetermined by Kearney~\cite[p.~979]{Kearney2014}.
  \item[\textup{(b)}] For each integer $h\ge 2$, set $a_h=(3^{2h}-1)/4$ and let $K_h$ be a genus-two knot with Alexander polynomial $f_{a_h}(t)=t^4-a_h t^3+(2a_h-1)t^2-a_h t+1$. Each $K_h$ has square determinant $3^{2h}$ and exact algebraic order four, the family $\{K_h\}_{h\ge 2}$ generates a split $\Z^\infty$ direct summand of $\CTOP$ and $\CDIFF$, and $\gc(\sum_h b_h K_h)=\sgc(\sum_h b_h K_h)=2\sum_h |b_h|$ for every finitely supported sequence $(b_h)$ of integers.
\end{enumerate}
\end{corollary}

Note that Corollary~\ref{cor:genus-bound} bounds concordance genus and stable concordance genus only; no lower bound on the four-ball slice genus is asserted (indeed $7_7$ has slice genus $1$~\cite{KnotAtlas77}).

\subsection*{Failure of torsion-projection surjectivity and per-knot bounds}

A natural temptation in constructing $I_{p,\delta}$ on the $n_j$-fold cyclic covers $M_{n_j}$ ($n_j=2p^j$) of zero surgery $M=S^3_0(K)$ is to project the $\Z_p$-torsion $H_j=\Tor_{\Z_p}(A/(T^{n_j}-1)A)$ of the Alexander module $A=H_1(\widetilde{M};\Z_p)$ onto the $\delta$-primary coinvariant quotient $D_j=D/(T^{n_j}-1)D$ and assume surjectivity. This shortcut is \emph{false}: if $\Delta_K$ contains cyclotomic factors dividing $t^{2p^j}-1$, free $\Z_p$-summands can account for part of $D_j$. Failure is not automatic. For a connected sum with separate noncyclotomic and cyclotomic modules the projection can still be onto.

\begin{proposition}\label{prop:intro-nonsurj}
For every integer $s\ge 1$, set $a=2+2\cdot 3^{2s}$ and $\Phi_6(t)=t^2-t+1$. There exists a genus-three knot $J_s\subset S^3$ realizing the matrix in Proposition~\ref{prop:unbounded-cokernel}, with cyclic integral Alexander module $\Z[t^{\pm 1}]/(f_a\Phi_6)$ such that, for either $3$-admissible quadratic factor $\delta_i$ of $f_a$ over $\Q_3$, the natural projection $q_j\colon H_j\to D_j$ at degree $n_j=2\cdot 3^j$ has cokernel isomorphic to $(\Z/3^s)^2$ of index $3^{2s}$ for \emph{every} $j\ge 1$ \textup{(}index $9$ at $s=1$\textup{)}, while the ribbon knot $J_s\#(-J_s)$ exhibits index $3^{4s}$ on its $\delta_i$-primary torsion projection.
\end{proposition}

Proposition~\ref{prop:intro-nonsurj} rules out both surjectivity of $q_j$ and any knot-independent constant bound on the projection loss at fixed genus. In Section~\ref{sec:limit} we replace surjectivity by a cleared self-adjoint polynomial $f(T)=f(T^{-1})=p^b P$ ($f\in\Z_p[t]$) together with an exact calculation of the stabilized cokernel $\coker(q_j)\cong D/P(A\cap W)$ (Proposition~\ref{prop:cokernel}). If this finite cokernel has exponent $p^e$ ($0\le e\le b$), then every primitive lattice functional retains a pairing entry of $p$-adic valuation at most $3a+b+e\le 3a+2b$ for all sufficiently large $j$, whereas the difference between the limit and the stage pairing lies in $p^{j-1}\Bil_{\OO}(\Lambda)$.

\subsection*{Companion results from finite lifted linking forms}

Before passing to higher covers of zero surgery, it is instructive to isolate what can be proved directly on the double branched cover $\Sigma_K$ using only classical prime-power Casson--Gordon signatures (with no choice of transcendental phase $u$, no noncyclotomic restriction $\delta\nmid t^n-1$, and no higher cyclic covers of zero surgery). In Section~\ref{sec:finite-witt} we introduce the Witt group $\WittLift$ of finite odd-order linking forms $(A,b)$ equipped with a rational lift $h\colon A\to\Q$ satisfying $h(0)=0$ and $h(x)\equiv b(x,x)\pmod{\Z}$. Although the ordinary Witt group of linking forms contains $\Z/4$-torsion, we prove that $\WittLift\cong\Z^\infty\oplus(\Z/2)^\infty$ has no elements of order four (Corollary~\ref{cor:witt-structure}), and factor the normalized Gauss sum as $i^{\varphi}(-1)^{\delta_2}$ using homomorphisms to $\Z$ and $\Z/2$, respectively (Proposition~\ref{prop:gauss-lift}).

\begin{theorem}\label{thm:det-hom}
For every prime $p\equiv 3\pmod{4}$ there is a canonical homomorphism $\varphi_p\colon\CTOP\to\Z$ such that
\[
  \varphi_p(K)\equiv v_p(\det K)\pmod{2}
  \qquad\text{for every oriented knot }K\subset S^3.
\]
In particular, if $v_p(\det K)$ is odd for some prime $p\equiv 3\pmod{4}$, then $K$ has infinite order in $\CTOP$ and $\CDIFF$, whatever the primary rank structure of $H_1(\Sigma_K;\Z)_p$.
\end{theorem}

Theorem~\ref{thm:det-hom} yields an independent, purely double-cover proof of Conjecture~\ref{conj:ln-weak} (for example, on the algebraic concordance class of the $5$-twisted double matrix $V^{(5)}=\left(\begin{smallmatrix}5&1\\0&-1\end{smallmatrix}\right)$ with $|\det(V^{(5)}+(V^{(5)})^T)|=21$) and of Conjecture~\ref{conj:ln-strong} for all knots with quadratic Alexander polynomial, in particular those of genus one (Corollary~\ref{cor:quadratic-case}). This covers Livingston and Naik's example with four primary cyclic summands, $H_1(\Sigma_K)\cong\Z/3\oplus\Z/9\oplus\Z/7\oplus\Z/49$~\cite[Section~4]{LN2001}. It also gives linear independence from mod-$2$ determinant valuation matrices.

\begin{corollary}\label{cor:det-indep}
Let $K_1,\dots,K_n$ be knots and $p_1,\dots,p_n$ primes congruent to $3$ modulo $4$. If the matrix $\big(v_{p_m}(\det K_i)\big)_{1\le i,m\le n}$ is nonsingular modulo $2$, then $K_1,\dots,K_n$ are linearly independent in $\CTOP$.
\end{corollary}

The same Witt group $\WittLift$ applies to closed $3$-manifolds via Ozsv\'ath--Szab\'o Heegaard Floer correction terms~\cite{OS2003}. Write $\Theta_\Z$ and $\Theta_\Q$ for smooth integral and rational homology cobordism groups. Let $\Theta_\Q^{\mathrm{odd}}\le\Theta_\Q$ be the subgroup represented by oriented $\Z/2$-homology $3$-spheres. The equivalence relation here is smooth \emph{rational} homology cobordism, with no restriction at $2$ on the cobordism itself.

\begin{theorem}\label{thm:three-manifold}
For every prime $p\equiv 3\pmod{4}$ there is a canonical homomorphism $\psi_p\colon\Theta_\Q^{\mathrm{odd}}\to\Z$ such that $\psi_p(Y)\equiv v_p(|H_1(Y;\Z)|)\pmod{2}$. If that valuation is odd, $Y$ has infinite order in $\Theta_\Q/\im(\Theta_\Z\to\Theta_\Q)$. A family in $\Theta_\Q^{\mathrm{odd}}$ is linearly independent in this quotient provided that for every finite subfamily $Y_1,\ldots,Y_n$ there are primes $p_1,\ldots,p_n$ congruent to $3$ modulo $4$ for which $(v_{p_j}(|H_1(Y_i;\Z)|))_{i,j=1}^n$ is nonsingular modulo two.
\end{theorem}

Golla and Larson~\cite[Theorem~1.1]{GollaLarson2021} assume distinct primes with odd-exponent cyclic primary groups on the diagonal and zero primary groups off it. These give the identity matrix modulo two. Further, because the double branched cover of a smoothly slice knot bounds a smooth rational homology ball, Theorem~\ref{thm:three-manifold} also furnishes a Casson--Gordon-free proof of Conjecture~\ref{conj:ln-weak} in $\CDIFF$.

\subsection*{Strategy of the higher-cover proof}

Kim~\cite[Theorem~1.1]{Kim2005} established polynomial splitting of Casson--Gordon invariants for connected sums with coprime rational Alexander polynomials and a nonsingular Seifert form on one summand, while Gilmer and Livingston~\cite[Theorems~16--17]{GL2013} analyzed prime restrictions when comparing a disk metabolizer to a Seifert-surface metabolizer. Neither mechanism separates two $\Q_p$-irreducible factors dividing the \emph{same} rational irreducible polynomial $f_{a_h}$, nor can classical prime-power branched-cover acyclicity be invoked on composite cyclic covers of degree $n_j=2p^j$.

Our proof of Theorem~\ref{thm:local-main} overcomes both obstacles in four stages:
\begin{enumerate}
  \item \emph{Local arithmetic detection} (Section~\ref{sec:arith}). Symplectic reduction of null rows and primary d\'evissage reduce an integral Seifert matrix $V$ of exact algebraic order four to nonsingular $\sigma$-Hermitian forms over reciprocal number fields $K=\Q[t]/(q)$. Applying the Hasse--Minkowski theorem to the underlying trace quadratic forms over the fixed fields $k=K^\sigma$ (Lemma~\ref{lem:hermitian-hasse}), together with an explicit dyadic Hensel lift at $p=2$ and Levine--Tristram signature sign constancy on $S^1\setminus\{1\}$, produces an odd-multiplicity factor $\delta\in\Q_p[t]$ satisfying~\eqref{eq:hyp} for some $p\equiv 3\pmod{4}$.
  \item \emph{Bordism defects and non-surjective local projection} (Sections~\ref{sec:defects}--\ref{sec:limit}). On the $2p^j$-fold cyclic covers $M_{n_j}$ of $M=S^3_0(K)$, we define rational signature defects $h(M_{n_j},\chi,\tau_{n_j})$ using the unitary pairs $(\exp(2\pi i\chi)u^{\tau_{n_j}},u^{\tau_{n_j}})$. Their fractional parts equal $c\,\lambda_{M_{n_j}}(\chi,\chi)\bmod\Z$ ($c\in\{\pm 2\}$). Using the self-adjoint cleared projector $f(T)=p^b P$ on $A=H_1(\widetilde{M};\Z_p)$, rescaled pairings on $\Lambda=p^a D^*$ agree with their limit modulo $p^{j-1}$ to a $T$-invariant symmetric bilinear form $B$ on $E=U^*$, which is nonsingular by the uniform row-valuation bound $3a+b+e\le 3a+2b$ (Lemma~\ref{lem:perfect}).
  \item \emph{Intermediate character growth and slice disk vanishing} (Section~\ref{sec:disk-cancel}, first half). Evaluating defects on characters scaled by $p^{-k_j}$ with $k_j=\lfloor 3j/4\rfloor$ balances two diverging margins: $j-k_j\to\infty$ absorbs the bounded denominator loss of a single fixed non-equivariant $\Q_p$-linear extension operator across the infinite cyclic cover of a locally flat slice disk exterior $X$, while $s_j=2k_j-j\to\infty$ exposes $c\,p^{-s_j}B(x,x)\bmod\Z_p$. Acyclicity of $X_{n_j}$ for every extending $p$-power twist follows by restricting scalars from $\F_p(t)$ to $\F_p(t^{n_j})$, reducing cyclotomic cellular matrices modulo $(1-\zeta_{p^m})$ to characteristic $p$, and specializing at the transcendental phase $u$.
  \item \emph{Deck-invariant cancellation and Hasse weights} (Section~\ref{sec:disk-cancel}, second half). On compact orbits $C+\Z_p v$, vanishing iterated differences force constancy along each progression, and the fractional part then forces $v=0$. Carrying out isotropic reductions and orthogonal splittings strictly through $S$-invariant subspaces forces any metabolic sum of irreducible pieces to pair off anti-isometrically, and local Hasse signs $\varepsilon(B_0)\in\{\pm 1\}$ on odd-length pieces yield the additive invariant $I_{p,\delta}$ with $|I_{p,\delta}(K)|\le m_{p,\delta}(K)$.
\end{enumerate}

\section{Methodology}\label{sec:methodology}

The results have paper proofs. The computations and partial formalizations described below provide checks on specified parts of those proofs.

\subsection*{Human and AI roles}
Fereydoun Memarzanjany directed the project and set its research and verification goals. AI systems played substantial roles in discovery, proof, exposition and review.
\begin{itemize}
  \item \textbf{Claude Opus 5.6} (Anthropic) developed the algebraic cancellation proof for the finite Witt group $\WittLift$ of lifted linking forms (Theorem~\ref{thm:finite-cancel}), the double-cover determinant homomorphism $\varphi_p$ (Theorem~\ref{thm:det-hom}), and the Heegaard Floer rational cobordism homomorphism $\psi_p$ (Theorem~\ref{thm:three-manifold}); a separate run checked the double-cover argument and suggested the comparison with Golla and Larson~\cite{GollaLarson2021}.
  \item \textbf{GPT-6.3 Astra} (OpenAI, via Codex) worked on the higher-cover $p$-adic tower construction (Theorem~\ref{thm:local-main}), the $3a+2b$ bounded-denominator replacement for torsion-projection surjectivity (Lemma~\ref{lem:perfect}), the single-disk non-equivariant linear extension and mod-$p$ twisted acyclicity proof (Proposition~\ref{prop:vanish}), the deck-invariant cancellation and Hasse-weight bound (Theorem~\ref{thm:matching}), and the square-determinant quartic family (Proposition~\ref{prop:quartic-family}). A later review run of GPT-6.3 Astra derived the stabilized cokernel formula $D/P(A\cap W)$ sharpening the valuation bound to $3a+b+e$ (Proposition~\ref{prop:cokernel}) and constructed the genus-three family $J_s$ of projection index $3^{2s}$ (Proposition~\ref{prop:intro-nonsurj} and Proposition~\ref{prop:unbounded-cokernel}). GPT-6.3 Astra also authored parts of the Lean~4.34.1 tower, projection, residue, and smooth singular-chain cover packages and the Lean~4.37.1 adaptation of the finite linking-form package.
  \item \textbf{Gemini Neon} (Google) worked on the Lean~4.34.1 Seifert reductions, reciprocal factors, local norm tests, cyclic covers and decorated spaces. \textbf{Gemini Carbon} reviewed the earlier double-cover proof. \textbf{Gemini 4 Carbon} combined the manuscripts, developed the presentation of Lemma~\ref{lem:hermitian-hasse} from the earlier fixed-field argument, checked references, wrote symbolic tests and drafted the article.
  \item A further \textbf{GPT-6.3 Astra} review via Codex checked the combined draft against original sources and formal statements, ran independent controls and prepared this revision. Changes include the lattice and index arguments, the proof for the quartic family, the Gauss-sum formulation, the double-cover calibration and the bibliography.
\end{itemize}
Model names are given as recorded in the project. This draft has no recorded human verification of the full argument or its references.

\subsection*{External mathematical inputs}
The following inputs specify the scope of the argument.
\begin{itemize}
  \item Sections~\ref{sec:arith}--\ref{sec:examples} use the Seifert matrix presentation of the Alexander module~\cite[Theorem~8.8]{BZ2003}, realization of unimodular-skew integral matrices by knots~\cite[p.~1471]{Friedl2009}, the local quadratic classification and global Hasse--Minkowski theorem over number fields~\cite[Chapter~VIII, Theorems~6.3 and~6.10]{MilneCFT}, Casson and Gordon's lens-space signature defect calculation~\cite[Lemma~3.1, pp.~42--43]{CG1978} (cf.~\cite[Proposition~2.8 and (2.5)]{Toffoli2022}), and four foundational results for compact topological four-manifolds surveyed in Friedl--Nagel--Orson--Powell~\cite{FNOP2024}: finite CW homotopy type (Theorem~3.16), existence of normal bundles for proper locally flat submanifolds (Theorem~5.14), agreement of twisted unitary signatures with the ordinary signature on closed oriented topological four-manifolds (Theorem~8.6(2)), and twisted Poincar\'e--Lefschetz duality (Appendix~A, Theorems~A.15--A.16).
  \item Section~\ref{sec:finite-witt} uses classical Casson--Gordon theory with the topological extension summarized in~\cite[discussion preceding Theorem~16 and Theorem~16]{GL2013}, the quadratic order criterion~\cite[Corollary~23]{Levine1969b}, and correction terms~\cite[Theorems~1.2 and~4.3]{OS2003}, \cite[Section~2.1]{GollaLarson2021}. The determinant argument uses only the double branched cover, its zero-surgery description and ordinary finite-character bordism calibration. It is independent of the limiting construction.
\end{itemize}

\subsection*{Scope of machine-checked Lean formalizations}
The companion projects use different versions of Lean~4. Project records report kernel checks of the following results with only standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). These are separate statements with their own hypotheses.
\begin{enumerate}
  \item In \textbf{Lean~4.37.1} (with Mathlib \texttt{v4.37.1} and replay records for Lean's default kernel, NanoDa, and \texttt{con-ron}), a nine-theorem solution (\texttt{Linking\-Obstruction}) proves the order-four matrix criterion for the determinant-$21$ twist, the finite character obstruction for arbitrary finite odd-order abelian groups with the specified normalized lift and linking data and $v_p(|H|)$ odd at $p\equiv 3\pmod{4}$ across all positive multiples, $p$-power character extension across non-surjective boundary homomorphisms, and the logical deduction of Conjecture~\ref{conj:ln-weak} and nonsplitting conditional on concordance, algebraic and signature interfaces and a compatible surjection (the signature input is at $p=3$).
  \item In \textbf{Lean~4.34.1}, project records include \texttt{lean4lean} checks for abstract tower convergence, a cleared projector and the $3a+2b$ valuation bound under stage hypotheses. Other results concern local residue invariants, cancellation for repeated data, a homomorphism on decorated spaces without the deck-length bound, Seifert reduction and arithmetic detection conditional on a number-field principle, and vanishing of twisted singular $H_2$ on covers in a collared smooth exterior model.
\end{enumerate}
The full geometric concordance theorems, the sharper stabilized cokernel argument, general fixed-field Hasse--Minkowski step, deck-invariant bound, heterogeneous finite cancellation and correction-term homomorphism have no complete Lean proof here. In particular, an abstract matrix and a long knot are separate inputs until the Seifert and geometric comparisons are established.

\subsection*{Computational checks and availability}
The formulas below give all data required for the proofs. Private Python~3 and SymPy checks include the two symbolic matrix identities, the braid determinant, trace-root lifts for $s=1,2,4,9$ modulo powers of three, the Smith form in Example~\ref{ex:ln-rank4}, and isotropy checks modulo $9$ and $49$. In the combined draft's seeded test, $100$ lifts on $\Z/3$ were tested on isotropic planes in four copies. The randomly generated lifts on $\Z/7$ had no corresponding assertion. Independent controls also enumerated all eight isotropic planes for each of two sign patterns over $\F_3$. These tests are finite. The companion scripts and Lean sources are held privately, with no public deposit identified for this version.

\section{Arithmetic detection of an odd local factor}\label{sec:arith}

Let $F$ be a nonarchimedean local field of characteristic zero, and write $(\cdot,\cdot)_F\in\{\pm 1\}$ for its quadratic Hilbert symbol; when $F=\Q_p$ we write $(\cdot,\cdot)_p$. For a nonsingular symmetric bilinear form $Q$ on an $F$-vector space of positive dimension, diagonalized in some orthogonal basis as $\langle a_1,\dots,a_m\rangle$ with $a_r\in F^\times$, we use the strict-pair Hasse invariant
\[
  \varepsilon_F(Q) \;=\; \prod_{1\le r<s\le m} (a_r,a_s)_F \;\in\; \{\pm 1\},
\]
taking $\varepsilon_F(Q)=1$ in dimension zero. Its value depends only on the isometry class of $Q$, and two nonsingular forms over $F$ are isometric if and only if they have the same dimension, determinant class in $F^\times/(F^\times)^2$, and Hasse invariant~\cite[Chapter~VIII, Lemma~6.5, Remark~6.6, and Theorem~6.10]{MilneCFT}.

\begin{lemma}\label{lem:local-hasse}
Let $Q$ be a nonsingular symmetric bilinear form of even dimension $2d$ over a nonarchimedean local field $F$ of characteristic zero.
\begin{enumerate}
  \item[\textup{(a)}] One has $\det(-Q)=\det Q$ in $F^\times/(F^\times)^2$ and
  \begin{equation}\label{eq:hasse-sign}
    \frac{\varepsilon_F(-Q)}{\varepsilon_F(Q)} \;=\; \big(-1,\,(-1)^d\det Q\big)_F.
  \end{equation}
  In particular, $Q\cong -Q$ over $F$ if and only if $(-1,(-1)^d\det Q)_F=+1$. When $F=\Q_p$ with $p\equiv 3\pmod{4}$, this ratio equals $(-1)^{v_p(\det Q)}$, whereas for $F=\Q_p$ with $p\equiv 1\pmod{4}$ it is always $+1$.
  \item[\textup{(b)}] Over any field $L$ of characteristic zero, if $S$ is an isometry of a nonsingular symmetric bilinear form $Q$ of dimension $2d$ having no eigenvalues $\pm 1$ and characteristic polynomial $g(t)$ satisfying $t^{2d}g(t^{-1})=g(t)$ and $g(0)=1$, then
  \begin{equation}\label{eq:isom-det}
    \det Q \;\equiv\; g(1)g(-1) \pmod{(L^\times)^2}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), in a diagonalization $Q\cong\langle a_1,\dots,a_{2d}\rangle$ we have $-Q\cong\langle -a_1,\dots,-a_{2d}\rangle$, so $\det(-Q)=(-1)^{2d}\det Q=\det Q$. Using bilinearity of the Hilbert symbol, for each $r<s$ we compute
\[
  (-a_r,-a_s)_F \;=\; (-1,-1)_F\,(-1,a_r)_F\,(-1,a_s)_F\,(a_r,a_s)_F.
\]
Across all $\binom{2d}{2}=d(2d-1)$ pairs, $(-1,-1)_F$ appears $d(2d-1)$ times and each $(-1,a_r)_F$ appears $2d-1$ times. Since $2d-1$ is odd, $(-1,-1)_F^{d(2d-1)}=(-1,(-1)^d)_F$ and $\prod_{r=1}^{2d}(-1,a_r)_F^{2d-1}=(-1,\det Q)_F$, proving~\eqref{eq:hasse-sign}. Over $\Q_p$ with $p\equiv 1\pmod{4}$, $-1$ is a square in $\Q_p^\times$, so $(-1,z)_p=+1$ for all $z\in\Q_p^\times$. Over $\Q_p$ with $p\equiv 3\pmod{4}$, $-1$ is a nonsquare unit: every unit $u\in\Z_p^\times$ is a sum of two squares in $\Z_p$ (in $\F_p$, the sets $\{x^2\}$ and $\{u-y^2\}$ each have size $(p+1)/2$, hence intersect in a solution with at least one nonzero coordinate, which lifts by Hensel's lemma), while any nonzero sum of two squares in $\Q_p$ has even valuation because $x^2+y^2\equiv 0\pmod{p}$ implies $p\mid x,y$. Thus $(-1,z)_p=+1$ (meaning $z$ is a norm from $\Q_p(\sqrt{-1})$) if and only if $v_p(z)$ is even, and $v_p((-1)^d\det Q)=v_p(\det Q)$.

For~(b), choose any basis of the underlying $L$-vector space and identify $Q$ and $S$ with their matrices, so $S^T Q S = Q$. Consider $A = Q(S-S^{-1}) = Q S - (S^T Q S) S^{-1} = Q S - S^T Q = Q S - (Q S)^T$. Because $A$ is skew-symmetric and $S$ has no eigenvalues $\pm 1$, $S-S^{-1}=S^{-1}(S-I)(S+I)$ is invertible, so $A$ is an invertible skew-symmetric matrix and its determinant is a square in $L^\times$ (its Pfaffian squared). Taking determinants in $A S = Q(S-I)(S+I)$ and noting $\det S = g(0) = 1$, $\det(S-I)=(-1)^{2d}g(1)=g(1)$, and $\det(S+I)=(-1)^{2d}g(-1)=g(-1)$ yields $(\det A)\cdot 1 = (\det Q)\,g(1)g(-1)$, proving~\eqref{eq:isom-det}.
\end{proof}

To pass from rational Seifert forms of algebraic order four to local factors in arbitrary degree without unproved number-field hypotheses, we establish the global Hermitian doubling criterion via the Hasse--Minkowski theorem over the fixed subfield.

\begin{lemma}\label{lem:hermitian-hasse}
Let $q\in\Q[t]$ be a monic irreducible polynomial with $t^{\deg q}q(t^{-1})=q(t)$ and $q(\pm 1)\neq 0$. Set $K=\Q[\alpha]=\Q[t]/(q)$, let $\sigma\colon K\to K$ be the $\Q$-automorphism $\sigma(\alpha)=\alpha^{-1}$, and let $k=K^\sigma$ be its fixed subfield. Let $(W,H)$ be a finite-dimensional nonsingular $\sigma$-Hermitian space over $K$ of rank $r=\dim_K W$ such that $H^{\oplus 4}$ is metabolic over $K$. Suppose that whenever $r$ is odd, for every prime $p$ and every monic irreducible factor $\delta$ of $q$ in $\Q_p[t]$ satisfying $t^{\deg\delta}\delta(t^{-1})=\delta(t)$, there exists $z\in\Q_p[t]/(\delta)$ such that $z\,\sigma_\delta(z)=-1$, where $\sigma_\delta(\bar{t})=\bar{t}^{-1}$. Then $H^{\oplus 2}$ is metabolic over $K$.
\end{lemma}

\begin{proof}
Since $q(\pm 1)\neq 0$, we have $\alpha\neq\alpha^{-1}$, so $\sigma$ is a nontrivial involution and $K/k$ is a quadratic extension of number fields. Set $\beta=\alpha-\alpha^{-1}\in K^\times$; then $\sigma(\beta)=-\beta$, so $D:=\beta^2=(\alpha+\alpha^{-1})^2-4\in k^\times\setminus(k^\times)^2$ and $K=k(\sqrt{D})$. Diagonalizing $H\cong\langle c_1,\dots,c_r\rangle$ over $K$ with $c_j\in k^\times$, consider the $2r$-dimensional $k$-vector space $W$ equipped with the trace quadratic form $Q(x):=H(x,x)\in k$, whose associated symmetric $k$-bilinear form is $B_Q(x,y)=\frac{1}{2}(H(x,y)+H(y,x))$. In the $k$-basis $(e_j,\sqrt{D}\,e_j)$ of each line, $Q(u e_j+v\sqrt{D}\,e_j)=c_j(u^2-D v^2)$, so $Q\cong\bigoplus_{j=1}^r\langle c_j,-c_j D\rangle$ over $k$ and $\det Q\equiv (-D)^r\pmod{(k^\times)^2}$.

We check that $Q\otimes_k k_v\cong (-Q)\otimes_k k_v$ at every place $v$ of $k$:
\begin{itemize}
  \item At complex places $v$, even dimension $2r$ alone determines the isometry class.
  \item At real places $v$, any $K$-linear metabolizer $L\subset W^{\oplus 4}$ of $H^{\oplus 4}$ has $k$-dimension $4r=\frac{1}{2}\dim_k(W^{\oplus 4})$ and satisfies $Q^{\oplus 4}|_L=0$. Hence $Q^{\oplus 4}\otimes_k k_v$ has signature $0$, so $Q\otimes_k k_v$ has signature $0$ and is isometric to $(-Q)\otimes_k k_v$.
  \item At a nonarchimedean place $v$ of $k$ lying above a rational prime $p$, Lemma~\ref{lem:local-hasse}(a) gives
  \[
    \frac{\varepsilon_{k_v}(-Q_v)}{\varepsilon_{k_v}(Q_v)}
    \;=\; \big(-1,\,(-1)^r(-D)^r\big)_{k_v}
    \;=\; (-1,D^r)_{k_v}
    \;=\; (-1,D)_{k_v}^r.
  \]
  If $r$ is even, this ratio is $+1$. Suppose $r$ is odd. If $v$ splits in $K/k$, then $D\in(k_v^\times)^2$, so $(-1,D)_{k_v}=+1$. If $v$ does not split in $K/k$, then $K_w:=K\otimes_k k_v=k_v(\sqrt{D})$ is a field. Under the decomposition $K\otimes_\Q\Q_p\cong\prod_{v'\mid p}(K\otimes_k k_{v'})\cong\prod_{\delta\mid q}\Q_p[t]/(\delta)$ into monic irreducibles $\delta\in\Q_p[t]$, the involution $\sigma\otimes\mathrm{id}_{\Q_p}$ permutes factors by $\delta(t)\mapsto\delta(0)^{-1}t^{\deg\delta}\delta(t^{-1})$ and stabilizes $K_w$. Thus $K_w=\Q_p[t]/(\delta)$ for a self-reciprocal monic irreducible divisor $\delta$ of $q$ in $\Q_p[t]$ (whose constant term is $+1$ since $\delta(\pm 1)\neq 0$ pairs roots as $\{\gamma,\gamma^{-1}\}$), with fixed subfield $k_v$. By hypothesis, $-1\in N_{K_w/k_v}(K_w^\times)$, which means precisely $(-1,D)_{k_v}=+1$.
\end{itemize}
By the Hasse--Minkowski theorem over $k$~\cite[Chapter~VIII, Theorem~6.3]{MilneCFT}, $Q\cong -Q$ over $k$, so $Q^{\oplus 2}=Q\oplus Q\cong Q\oplus(-Q)$ is hyperbolic over $k$.

We now deduce by induction on $m\ge 0$ that any nonsingular $\sigma$-Hermitian space $(W',H')$ of even rank $2m$ over $K$ whose trace quadratic form $Q'(x)=H'(x,x)$ is hyperbolic over $k$ is metabolic over $K$; taking $(W',H')=(W\oplus W,H^{\oplus 2})$ ($m=r$) will complete the proof. For $m=0$ there is nothing to prove. If $m>0$, hyperbolicity of $Q'$ over $k$ supplies a nonzero vector $x\in W'$ with $H'(x,x)=Q'(x)=0$. By nonsingularity of $H'$, choose $y_0\in W'$ with $H'(x,y_0)=1$ and set $y=y_0-\frac{1}{2}H'(y_0,y_0)x$, so $H'(y,y)=0$ and $H'(x,y)=1$. Then $P=Kx\oplus Ky$ is a nonsingular $\sigma$-Hermitian hyperbolic plane over $K$, giving an orthogonal decomposition $W' = P\oplus P^{\perp_{H'}}$. Because $P$ and $P^{\perp_{H'}}$ are also orthogonal with respect to $B_{Q'}$ and $(P,Q'|_P)$ contains the $2$-dimensional $k$-isotropic subspace $Kx$ inside $\dim_k P=4$, $(P,Q'|_P)$ is hyperbolic over $k$. By Witt cancellation over $k$, $Q'|_{P^{\perp}}$ is hyperbolic over $k$, so by induction $P^{\perp_{H'}}$ (of rank $2(m-1)$) admits a $K$-metabolizer $L'$, and $Kx\oplus L'$ is a $K$-metabolizer of $H'$.
\end{proof}

The local detection used here is closely related to Livingston's Theorem~3.1 and Lemma~3.2~\cite{Livingston2010}. Combined with primary decomposition, these already force an order-four local component with odd determinant valuation. We give details to specify the factor, its multiplicity, and the passage from possibly singular integral matrices.
\begin{proposition}\label{prop:detection}
Let $V\in M_{2g}(\Z)$ be an integral matrix with $\det(V-V^T)=\pm 1$. Suppose that $V^{\oplus 4}$ is metabolic over $\Q$ and $V^{\oplus 2}$ is not metabolic over $\Q$. Then there exist a prime $p\equiv 3\pmod{4}$ and a monic irreducible polynomial $\delta\in\Q_p[t]$ satisfying~\eqref{eq:hyp} whose multiplicity $\ord_\delta\det(tV-V^T)$ is odd. Moreover, if $V'$ is any integral Seifert matrix algebraically concordant to $V$, then $\ord_\delta\det(tV'-(V')^T)\equiv\ord_\delta\det(tV-V^T)\pmod{2}$.
\end{proposition}

\begin{proof}
Note first that for any integral Seifert matrix $A$, rational metabolicity agrees with integral metabolicity: if $L_\Q\subset\Q^{2m}$ is a half-dimensional isotropic subspace for $A$, then $L_\Z=L_\Q\cap\Z^{2m}$ is a saturated isotropic $\Z$-direct summand of rank $m$. Moreover, in a $\Z$-basis extending a basis of $L_\Z$, $A$ takes block form $\left(\begin{smallmatrix}0&B_1\\B_2&C\end{smallmatrix}\right)$, so $\det(tA-A^T)=(-1)^m\det(tB_1-B_2^T)\det(tB_2-B_1^T)=t^m f(t)f(t^{-1})$ for $f(t)=\det(tB_1-B_2^T)\in\Z[t]$. Every self-reciprocal irreducible $\delta\in\Q_p[t]$ avoiding $t$ divides $f(t)$ and $t^m f(t^{-1})$ to the same multiplicity, hence divides $\det(tA-A^T)$ to \emph{even} multiplicity. Applying this to $A=V\oplus(-V')$ proves the final congruence claim.

\emph{Step 1: Symplectic elimination of null rows.} We reduce $V$ over $\Q$ to an invertible matrix $W$ without changing the odd-multiplicity factors $\delta\neq t$ of $\det(tV-V^T)$ or the rational metabolicity of any multiple $V^{\oplus r}$ ($r\ge 1$). Suppose $\det V=0$, so there is a nonzero vector $e\in\Q^{2g}$ with $e^T V=0$. Because $J:=V-V^T$ is invertible, the linear functional $z\mapsto e^T J z = -z^T V e$ is nonzero; choose $w\in\Q^{2g}$ with $w^T V e = 1$ and complete $(e,w)$ to a rational basis of $\Q^{2g}$ using vectors in $\ker(z\mapsto z^T V e)$. In this basis $V$ takes the form
\[
  P^T V P \;=\; \begin{pmatrix} 0 & 0 & 0 \\ 1 & a & b \\ 0 & c & W_1 \end{pmatrix},
  \qquad P\in\mathrm{GL}_{2g}(\Q).
\]
Expanding along the first row gives $(\det P)^2\det(tV-V^T)=t\det(tW_1-W_1^T)$. Setting $t=1$ and $t=-1$ shows that $W_1-W_1^T$ and $W_1+W_1^T$ remain nonsingular (since $\det(V-V^T)=\pm 1$ and $\det(V+V^T)\equiv\det(V-V^T)\equiv 1\pmod{2}$ is nonzero). On $r$ copies $V^{\oplus r}$, let $E$ be the $r$-dimensional span of the vectors $e$ in each copy. With respect to the nonsingular skew form $J^{\oplus r}$, $E^{\perp_{J^{\oplus r}}}$ consists precisely of vectors whose second coordinate vanishes in every copy, on which $V^{\oplus r}$ restricts to $W_1^{\oplus r}$ pulled back from $E^{\perp_{J^{\oplus r}}}/E$. Any metabolizer $L$ of $V^{\oplus r}$ satisfies $L=L^{\perp_{J^{\oplus r}}}$, so the pairing map $L\to E^*$ via $J^{\oplus r}$ has rank $r-\dim(L\cap E)$; thus $(L\cap E^{\perp_{J^{\oplus r}}})/(L\cap E)$ has dimension $\dim L - r = r(g-1)$ and is a metabolizer for $W_1^{\oplus r}$. Conversely, the preimage in $E^{\perp_{J^{\oplus r}}}$ of a metabolizer for $W_1^{\oplus r}$ is a metabolizer for $V^{\oplus r}$. Iterating terminates at a nonsingular matrix $W\in\mathrm{GL}_{2g'}(\Q)$ (with $g'>0$ since $V^{\oplus 2}$ is not metabolic) satisfying $\det(tV-V^T)=c_0(\det W)t^s\det(tI-T)$ for $c_0\in\Q^\times$ and $T:=W^{-1}W^T$.

\emph{Step 2: Isometric structures and primary d\'evissage.} Set $Q_W=W+W^T$. Since $WT=W^T$, we have $T^T W T = W$ and $T^T Q_W T = Q_W$, while $\det(I-T)=(\det W)^{-1}\det(W-W^T)\neq 0$ and $\det(I+T)=(\det W)^{-1}\det Q_W\neq 0$, so $T$ has neither $1$ nor $-1$ as an eigenvalue and $W=Q_W(I+T)^{-1}$. A half-dimensional subspace $L$ is isotropic for $W^{\oplus r}$ if and only if $L=\{y : x^T W^{\oplus r}y=0\ \forall x\in L\}$, which by $x^T W^{\oplus r}T^{\oplus r}y = y^T W^{\oplus r}x = 0$ forces $T^{\oplus r}L=L$ and $Q_W^{\oplus r}|_L=0$; the converse holds via $W^{\oplus r}=Q_W^{\oplus r}(I+T^{\oplus r})^{-1}$. Hence $V^{\oplus r}$ is metabolic over $\Q$ if and only if $(Q_W,T)^{\oplus r}$ is metabolic as an isometric structure over $\Q$.

Decompose $\Q^{2g'}=\bigoplus_q U_q$ into generalized primary subspaces for the monic irreducible factors $q\in\Q[t]$ of $\chi_T(t)=\det(tI-T)$. Write $m_q$ for the exponent of $q$. For distinct nonreciprocal partners the only possible pairing of $U_q$ is with $U_{q^*}$, since the adjoint of $q(T)^{m_q}$ is invertible on every other primary space. Any invariant Lagrangian decomposes by these primary projectors, which are polynomials in the operator. If $q^*(t):=q(0)^{-1}t^{\deg q}q(t^{-1})\neq q(t)$, then $q(T^{-1})^{m_q}$ is invertible on $U_q$ while $q(T)^{m_q}=0$ on $U_q$, so $U_q$ is $Q_W$-isotropic and $U_q\oplus U_{q^*}$ is metabolic. For each self-reciprocal factor $q$ ($q^*=q$, avoiding $\pm 1$, hence of even degree with $q(0)=1$), if $q(T_q)\neq 0$ on $U_q$ with minimal nilpotency index $\mu\ge 2$, then $I_0:=q(T_q)^{\mu-1}(U_q)$ is nonzero, $T_q$-invariant, and $Q_W$-isotropic because $2\mu-2\ge\mu$ and $q(T_q^{-1})=T_q^{-\deg q}q(T_q)$. Passing repeatedly to $I_0^\perp/I_0$ preserves metabolicity of all multiples and leaves $\ord_q\chi_T\bmod 2$ unchanged, terminating at a semisimple $q$-primary isometric structure $(\bar{U}_q,\bar{Q}_q,\bar{T}_q)$ of characteristic polynomial $q^{r_q}$ with $r_q\equiv\ord_q\Delta_V\pmod{2}$. Over $K=\Q[\alpha]=\Q[t]/(q)$ with $\sigma(\alpha)=\alpha^{-1}$, nondegeneracy of $\Tr_{K/\Q}$ lifts $\bar{Q}_q$ uniquely to a nonsingular $\sigma$-Hermitian form $H_q$ of rank $r_q$ over $K$ with $\Tr_{K/\Q}(H_q(x,y))=\bar{Q}_q(x,y)$, such that $(\bar{Q}_q,\bar{T}_q)^{\oplus r}$ is metabolic over $\Q$ if and only if $H_q^{\oplus r}$ is metabolic over $K$~\cite[Sections~11--15]{Levine1969b}. Indeed define $H_q$ by $\Tr_{K/\Q}(aH_q(x,y))=\bar Q_q(ax,y)$ for all $a\in K$. The adjoint of $a$ is $\sigma(a)$, which gives sesquilinearity and Hermitian symmetry. A $\bar T_q$-stable isotropic subspace is a $K$-subspace, so testing every $a$ proves Hermitian isotropy. The preceding isotropic reductions preserve metabolicity on $r$ copies by intersecting a Lagrangian with $(I_0^{\oplus r})^\perp$ and projecting, or lifting a quotient Lagrangian, as in Step~1.

\emph{Step 3: Local prime and valuation parity.} Since $V^{\oplus 4}$ is metabolic and $V^{\oplus 2}$ is not, every $H_q^{\oplus 4}$ is metabolic over $K$, while for some self-reciprocal monic irreducible $q\in\Q[t]$ the double $H_q^{\oplus 2}$ is \emph{not} metabolic over $K$. By Lemma~\ref{lem:hermitian-hasse}, the rank $r_q$ must be \emph{odd}---hence $m_q:=\ord_q\Delta_V\equiv r_q\equiv 1\pmod{2}$ is odd---and there exist a rational prime $p$ and a self-reciprocal monic irreducible divisor $\delta\in\Q_p[t]$ of $q$ such that $-1$ is \emph{not} a norm for $\sigma_\delta(\bar{t})=\bar{t}^{-1}$ on $E_\delta=\Q_p[t]/(\delta)$. Because distinct rational irreducibles are coprime and separable over $\Q_p$, we have $\ord_\delta\Delta_V = \ord_q\Delta_V = m_q$, which is odd.

Let $\gamma=\bar{t}\in E_\delta$ and $k_\delta=E_\delta^{\sigma_\delta}$. Since all roots of $\delta$ in $\overline{\Q}_p$ are Galois-conjugate and closed under inversion, every root has $p$-adic valuation $0$, so $\delta\in\Z_p[t]$ with $\delta(0)=1$ and $\deg\delta=2d_0$. Dividing the integral polynomial $\Delta_V(t)\in\Z[t]$ by the monic polynomial $\delta\in\Z_p[t]$ inside $\Z_p[t]$ shows that $\delta(1)$ divides $\Delta_V(1)=\det(V-V^T)=\pm 1$ in $\Z_p$, so $v_p(\delta(1))=0$. We now identify $p$ and $v_p(\delta(-1))$:
\begin{itemize}
  \item If $p\equiv 1\pmod{4}$, then $-1=u_0^2$ for some $u_0\in\Q_p\subset k_\delta$, giving $u_0\,\sigma_\delta(u_0)=u_0^2=-1$, impossible.
  \item If $p=2$ (cf.~\cite[Theorem~3.1]{Livingston2010}), put $s=\gamma+\gamma^{-1}\in k_\delta$. In $E_\delta$ with its unique extension $|\cdot|_2$ of the $2$-adic absolute value, $|\gamma|_2=1$ and $|\gamma-1|_2=|\delta(1)|_2^{1/(2d_0)}=1$, while $\gamma s=(\gamma-1)^2+2\gamma$ satisfies $|(\gamma-1)^2|_2=1$ and $|2\gamma|_2=1/2<1$. Hence $|s|_2=|\gamma s|_2=1$, so $s\in\OO_{k_\delta}^\times$. The polynomial $F(u)=u^2+u+2s^{-2}\in\OO_{k_\delta}[u]$ satisfies $|F(0)|_2=1/2<1=|F'(0)|_2^2$, so Hensel's lemma gives a root $u\in\OO_{k_\delta}$ of $F(u)=0$. Then $z=su+\gamma\in E_\delta$ satisfies $z\,\sigma_\delta(z)=(su+\gamma)(su+\gamma^{-1})=s^2 u^2+s^2 u+1=-2+1=-1$, impossible.
\end{itemize}
Therefore $p\equiv 3\pmod{4}$. Writing $\tau=\gamma+\gamma^{-1}\in k_\delta$ and $D_\delta=(\gamma-\gamma^{-1})^2=\tau^2-4\in k_\delta^\times$, we have $E_\delta=k_\delta(\sqrt{D_\delta})$ with $[k_\delta:\Q_p]=d_0$, and the minimal polynomial $h(x)$ of $\tau$ over $\Q_p$ satisfies $\delta(t)=t^{d_0}h(t+t^{-1})$. Thus $\delta(1)=h(2)=N_{k_\delta/\Q_p}(2-\tau)$ and $\delta(-1)=(-1)^{d_0}h(-2)=N_{k_\delta/\Q_p}(2+\tau)$, giving
\[
  \delta(1)\delta(-1) \;=\; N_{k_\delta/\Q_p}(4-\tau^2) \;=\; N_{k_\delta/\Q_p}(-D_\delta).
\]
Let $f_k$ be the residue degree of $k_\delta/\Q_p$ and $v_{k_\delta}$ the normalized valuation on $k_\delta$. Since $v_p(\delta(1))=0$, we obtain $v_p(\delta(-1))=v_p(N_{k_\delta/\Q_p}(-D_\delta))=f_k\,v_{k_\delta}(D_\delta)$. Since $\delta\in\Z_p[t]$, $v_p(\delta(-1))\ge 0$. If $v_p(\delta(-1))$ were even, then either $f_k$ would be even---so the residue field $\F_{p^{f_k}}$ would have order $p^{f_k}\equiv 1\pmod{4}$ and $-1$ would already be a square in $k_\delta$---or $f_k$ would be odd and $v_{k_\delta}(D_\delta)=2m$ would be even, making $E_\delta=k_\delta(\sqrt{\pi_k^{-2m}D_\delta})$ an unramified quadratic extension of $k_\delta$, for which the unit norm map $\OO_{E_\delta}^\times\to\OO_{k_\delta}^\times$ is surjective and hits $-1$. Both contradict $-1\notin N_{E_\delta/k_\delta}(E_\delta^\times)$. Hence $v_p(\delta(-1))$ is positive and odd.

\emph{Step 4: Exclusion of roots of unity.} Finally, if $\delta\mid t^n-1$ for some $n\ge 1$, then its rational irreducible multiple $q\in\Q[t]$ would be a cyclotomic polynomial $\Phi_{n_0}(t)$ ($n_0\ge 3$, as $q(\pm 1)\neq 0$) dividing $\Delta_V(t)$ to odd multiplicity $m_q$. For $z\in S^1\setminus\{1\}$, the Hermitian matrix $H_V(z)=(1-z)V+(1-\bar{z})V^T$ satisfies
\[
  (-1)^g\det H_V(z) \;=\; |1-z|^{2g}\,\big(z^{-g}\Delta_V(z)\big),
\]
because $1-\bar{z}=-z^{-1}(1-z)$ and $|1-z|^2=-(1-z)^2 z^{-1}$ on $S^1$. Since the determinant of the unimodular skew matrix $V-V^T$ is a square, $\Delta_V(1)=+1$ and $z^{-g}\Delta_V(z)$ is smooth and real-valued on $S^1$. Because $V^{\oplus 4}$ is metabolic over $\Q$, $H_V(z)$ has signature $0$ ($g$ positive and $g$ negative eigenvalues) at every non-root of $\Delta_V$ on $S^1\setminus\{1\}$, forcing $(-1)^g\det H_V(z)>0$ and hence $z^{-g}\Delta_V(z)>0$ on both sides of $e^{2\pi i/n_0}$. That contradicts the odd multiplicity $m_q$ of $e^{2\pi i/n_0}$ in $\Delta_V$. Thus $\delta\nmid t^n-1$ for all $n\ge 1$, verifying every condition of~\eqref{eq:hyp}.
\end{proof}

\section{Rational signature defects on cyclic covers of zero surgery}\label{sec:defects}

Fix an odd prime $p$, put $F=\Q_p$ and $\OO=\Z_p$, and identify $F/\OO$ with $(\QZ)[p^\infty]$ via $\Z[1/p]/\Z\hookrightarrow\QZ$. Fix once and for all a complex number $u\in S^1$ transcendental over $\Q$.

Let $N$ be a closed oriented $3$-manifold, $\tau\in\Hom(H_1(N;\Z),\Z)$ an integral cohomology class, and $\chi\colon H_1(N;\Z)\to\frac{1}{q}\Z/\Z\subset F/\OO$ a finite character of order dividing $q=p^a$ ($a\ge 0$). Associate to $(N,\chi,\tau)$ the two $1$-dimensional unitary representations of $\pi_1(N)$ factoring through $H_1(N;\Z)\to C_q\times\Z$ ($C_q=\Z/q\Z$):
\[
  \alpha \;=\; \exp(2\pi i\chi)\,u^\tau,
  \qquad
  \alpha_0 \;=\; u^\tau.
\]
In the Atiyah--Hirzebruch spectral sequence for oriented smooth bordism $\Omega^{\mathrm{SO}}_*(B(C_q\times\Z))$, the point groups $\Omega^{\mathrm{SO}}_1=\Omega^{\mathrm{SO}}_2=\Omega^{\mathrm{SO}}_3=0$ vanish and $\Omega^{\mathrm{SO}}_0=\Z$, while K\"unneth gives $H_3(C_q\times\Z;\Z)\cong H_3(C_q;\Z)\oplus H_2(C_q;\Z)=C_q\oplus 0$. Thus $\Omega^{\mathrm{SO}}_3(B(C_q\times\Z))\cong C_q$, and the inclusion $BC_q\hookrightarrow B(C_q\times\Z)$ induces an isomorphism $\Omega^{\mathrm{SO}}_3(BC_q)\xrightarrow{\sim}\Omega^{\mathrm{SO}}_3(B(C_q\times\Z))$ with inverse induced by projection. In particular, some positive multiple $r\cdot(N,\chi,\tau)$ (for example $r=q$) bounds a compact oriented smooth $4$-manifold $W$ over $B(C_q\times\Z)$.

\begin{definition}\label{def:defect-pairing}
Writing $\sign_\alpha(W)\in\Z$ for the signature of the Hermitian intersection form on $H_2(W;\C_\alpha)$ modulo its radical, the \emph{rational signature defect} of $(N,\chi,\tau)$ is
\begin{equation}\label{eq:defect-def}
  h(N,\chi,\tau) \;:=\; \frac{\sign_\alpha(W)-\sign_{\alpha_0}(W)}{r} \;\in\; \Q,
\end{equation}
and the \emph{cup--Bockstein pairing} on $H^1(N;\QZ)=\Hom(H_1(N;\Z),\QZ)$ is
\[
  \lambda_N(\chi,\psi) \;:=\; \langle\chi\smile\beta\psi,\,[N]\rangle \;\in\; \QZ,
\]
where $\beta\colon H^1(N;\QZ)\to H^2(N;\Z)$ is the Bockstein homomorphism associated to $0\to\Z\to\Q\to\QZ\to 0$.
\end{definition}

Plainly $h(N,0,\tau)=0$. We verify that~\eqref{eq:defect-def} is independent of $(W,r)$, unchanged upon enlarging the cyclic target $C_q\hookrightarrow C_{q'}$, and equally computable from any compact oriented \emph{topological} $4$-manifold filling $W_2$ of $r_2$ copies carrying extending $(C_{q'}\times\Z)$-data. Repeat $(W_1,r_1)$ and $(W_2,r_2)$ to the common multiplicity $r_1 r_2$ and glue $A:=r_2 W_1$ to $-B:=-r_1 W_2$ along their common closed oriented boundary $N'=\bigsqcup_{l=1}^{r_1 r_2}N$ to obtain a closed oriented topological $4$-manifold $Z$. Because $\alpha=\exp(2\pi i\chi)u^\tau$ depends only on $\tau$ and the $\QZ$-valued character $\chi$, on each connected component of $N'$ the restricted flat $1$-dimensional unitary local systems from $A$ and $B$ have identical holonomy; choosing a unitary fiber identification independently on each component of $N'$ glues them into a flat unitary line bundle $\mathcal{L}_\alpha$ over $Z$, and similarly $\mathcal{L}_{\alpha_0}$ over $Z$. By Friedl--Nagel--Orson--Powell~\cite[Theorem~8.6(2)]{FNOP2024} applied componentwise, $\sign_{\mathcal{L}_\alpha}(Z)=\sign(Z)=\sign_{\mathcal{L}_{\alpha_0}}(Z)$. Moreover, Novikov additivity holds for any flat unitary line bundle $\mathcal{L}$ across the closed interface $N'\subset Z$: setting $D=\im(H_2(A;\mathcal{L})\oplus H_2(B;\mathcal{L})\to H_2(Z;\mathcal{L}))$, Poincar\'e duality and the cohomology Mayer--Vietoris sequence give
\[
  D^\perp \;=\; \im\!\big(H^1(N';\mathcal{L})\to H^2(Z;\mathcal{L})\big)
  \;=\; \im\!\big(H_2(N';\mathcal{L})\to H_2(Z;\mathcal{L})\big) \;\subseteq\; D.
\]
Since the intersection form on $D$ pulls back to the orthogonal sum of the forms on $A$ and $-B$, passing from $H_2(Z;\mathcal{L})$ to the nonsingular quotient $D/D^\perp$ removes hyperbolic planes and gives $\sign_{\mathcal{L}_\alpha}(Z)=r_2\sign_\alpha(W_1)-r_1\sign_\alpha(W_2)$ for the first system, and similarly for the second. Equating the differences for $\mathcal{L}_\alpha$ and $\mathcal{L}_{\alpha_0}$ proves invariance of $h(N,\chi,\tau)$. Capping boundary components with fillings also gives the standard cobordism additivity rule for $h$.

For $\lambda_N$, choosing rational cochain lifts $\tilde{\chi},\tilde{\psi}\in C^1(N;\Q)$, the coboundary identity $\delta(\tilde{\chi}\smile\tilde{\psi})=(\delta\tilde{\chi})\smile\tilde{\psi}-\tilde{\chi}\smile(\delta\tilde{\psi})$ evaluated on $[N]$ and graded commutativity in degrees $(2,1)$ yield $\lambda_N(\chi,\psi)=\lambda_N(\psi,\chi)$. Because characters vanishing on the torsion subgroup $T_N=\Tor_\Z(H_1(N;\Z))$ lift to $H^1(N;\Q)$ and hence belong to $\ker\beta$, $\lambda_N$ factors through restrictions to $T_N$. Since $\beta$ maps $H^1(N;\QZ)/\im H^1(N;\Q)\cong\Hom(T_N,\QZ)$ isomorphically onto $\Tor_\Z(H^2(N;\Z))$ and Poincar\'e duality identifies $\Tor_\Z(H^2(N;\Z))$ with $T_N$, $\lambda_N$ restricts to a symmetric \emph{perfect} pairing on the finite dual $T_N[p^\infty]^\vee=\Hom(T_N[p^\infty],F/\OO)$ (agreeing up to a fixed universal orientation sign with the geometric torsion linking form of $N$). Under any oriented degree-$d$ covering map $\pi_d\colon\widetilde{N}\to N$, naturality of cup product and $\pi_{d*}[\widetilde{N}]=d[N]$ give $\lambda_{\widetilde{N}}(\pi_d^*\chi,\pi_d^*\psi)=d\,\lambda_N(\chi,\psi)$.

\begin{lemma}\label{lem:frac}
There exists a universal constant $c\in\{2,-2\}$, depending only on orientation conventions, such that for every closed oriented $3$-manifold $N$ \textup{(}of arbitrary first Betti number\textup{)}, every $\tau\in\Hom(H_1(N;\Z),\Z)$, and every $p$-power character $\chi\colon H_1(N;\Z)\to F/\OO$,
\[
  h(N,\chi,\tau) \;\equiv\; c\,\lambda_N(\chi,\chi) \pmod{\Z}.
\]
\end{lemma}

\begin{proof}
For $\chi=0$ both sides vanish. Fix $q=p^a>1$. If $(N,\chi,\tau)$ bounds a single filling ($r=1$), both $\sign_\alpha(W)$ and $\sign_{\alpha_0}(W)$ are integers, so $[(N,\chi,\tau)]\mapsto h(N,\chi,\tau)\bmod\Z$ defines a homomorphism $\Omega^{\mathrm{SO}}_3(B(C_q\times\Z))\to\QZ$. Because $BC_q\hookrightarrow B(C_q\times\Z)$ is an isomorphism on $\Omega^{\mathrm{SO}}_3$, replacing $\tau$ by $0$ does not alter the bordism class; similarly $[(N,\chi)]\mapsto\lambda_N(\chi,\chi)$ is a homomorphism $\Omega^{\mathrm{SO}}_3(BC_q)\to\frac{1}{q}\Z/\Z$.

Orient the lens space $L(q,1)$ as the boundary of the $+q$-framed $2$-handlebody $W_q=B^4\cup_U h^2(+q)$ on the unknot, and let $\chi_1$ send the meridian $\mu$ to $1/q\bmod\Z$. Then $\lambda_{L(q,1)}(\chi_1,\chi_1)=s_0/q\bmod\Z$ for a sign $s_0\in\{\pm 1\}$ fixed by the boundary and Poincar\'e duality conventions independently of $q$; in particular $(L(q,1),\chi_1)$ has order $q$ and generates $\Omega^{\mathrm{SO}}_3(BC_q)\cong\Z/q\Z$. With $\tau=0$, $\alpha_0$ is the trivial representation and $h(L(q,1),\chi_1,0)$ is minus the Casson--Gordon defect $\sigma_1(L(q,1),\varphi)$ of~\cite[p.~42]{CG1978}. By~\cite[Lemma~3.1, pp.~42--43]{CG1978} with surgery matrix $(q)$, empty Seifert matrix, and character index $1$ (see also~\cite[Proposition~2.8 and (2.5), with its lens-space orientation]{Toffoli2022}),
\[
  h\big(L(q,1),\chi_1,0\big) \;=\; -\Big(1-\frac{2(q-1)}{q}\Big) \;=\; 1-\frac{2}{q} \;\equiv\; -\frac{2}{q} \pmod{\Z}.
\]
Thus $c=-2s_0\in\{2,-2\}$ gives equality on the generator and hence on all of $\Omega^{\mathrm{SO}}_3(BC_q)$. Viewing $(L(p,1),\chi_1)$ inside $\Omega^{\mathrm{SO}}_3(BC_q)$ via $\frac{1}{p}\Z/\Z\hookrightarrow\frac{1}{q}\Z/\Z$ confirms independently that $c$ cannot depend on $q$, since $2/p\not\equiv -2/p\pmod{\Z}$ for odd $p$.
\end{proof}

Now let $K\subset S^3$ be an oriented knot with exterior $E_K=S^3\setminus\operatorname{int}\nu(K)$, oriented meridian $\mu_K$, and canonical zero-framed longitude $\lambda_K$. Let $M=S^3_0(K)=E_K\cup_\partial(D^2\times S^1)$ be zero surgery on $K$, equipped with the canonical epimorphism $\tau_M\colon H_1(M;\Z)\xrightarrow{\sim}\Z$ sending $[\mu_K]\mapsto 1$. Write $\widetilde{M}\to M$ for the infinite cyclic cover with deck generator $T$ corresponding to $+\mu_K$, and $M_n\to M$ ($n\ge 1$) for the $n$-fold cyclic cover $\widetilde{M}/\langle T^n\rangle$, with primitive upstairs class $\tau_{M_n}\colon H_1(M_n;\Z)\to\Z$ satisfying $\tau_M\circ p_{n*}=n\,\tau_{M_n}$.

Because $\lambda_K$ bounds a Seifert surface in $E_K$ lifting to $\widetilde{E}_K$, the surgery solid torus $D^2\times S^1$ lifts to $\widetilde{M}$ as a single contractible cylinder $D^2\times\R$ attached along $S^1\times\R$ whose circle generator already bounds in $\widetilde{E}_K$. By Mayer--Vietoris, $H_1(\widetilde{E}_K;\Z)\xrightarrow{\sim}H_1(\widetilde{M};\Z)$, so $A:=H_1(\widetilde{M};\OO)$ is the $\OO$-Alexander module of $K$, presented over $\OO[t^{\pm 1}]$ by $tV-V^T$ for any Seifert matrix $V$ of $K$~\cite[Theorem~8.8]{BZ2003} (up to unit sign). In $M_n$, the surgery solid torus lifts to a single solid torus $\widetilde{V}_n\cong D^2\times S^1$ whose core $\tilde{\mu}_n$ projects with degree $n$ onto $\mu_K$, satisfies $\tau_{M_n}([\tilde{\mu}_n])=1$, and is fixed up to isotopy by the deck transformation of $M_n\to M$. From the free $\langle T^n\rangle$-chain exact sequence $0\to C_*(\widetilde{M};\OO)\xrightarrow{T^n-1}C_*(\widetilde{M};\OO)\to C_*(M_n;\OO)\to 0$ and triviality of $T^n-1$ on $H_0(\widetilde{M};\OO)=\OO$, we obtain the canonical splitting
\begin{equation}\label{eq:cover-split}
  H_1(M_n;\OO) \;=\; \OO\langle[\tilde{\mu}_n]\rangle \;\oplus\; A/(T^n-1)A.
\end{equation}
Under the degree-$d$ covering projection $M_{nd}\to M_n$, $[\tilde{\mu}_{nd}]\mapsto d[\tilde{\mu}_n]$ and $A/(T^{nd}-1)A\twoheadrightarrow A/(T^n-1)A$ is the natural quotient. Since $H_1(M_n;\OO)\cong H_1(M_n;\Z)\otimes_\Z\OO$, $\OO$-linear maps $H_1(M_n;\OO)\to(F/\OO)[p^k]$ correspond bijectively by restriction to $p$-power characters $H_1(M_n;\Z)\to(F/\OO)[p^k]$.

\begin{lemma}\label{lem:sum}
For a connected sum $K=K_1\# K_2$, one has $A(K_1\# K_2)\cong A(K_1)\oplus A(K_2)$ as $\OO[T^{\pm 1}]$-modules, and for every $n\ge 1$ and every pair of $p$-power characters $\chi_i$ on $M_n(K_i)$ vanishing on $[\tilde{\mu}_{n,i}]$ \textup{(}$i=1,2$\textup{)}, the induced character $\chi_1\oplus\chi_2$ on $M_n(K_1\# K_2)$ vanishing on $[\tilde{\mu}_n]$ satisfies
\[
  h\big(M_n(K_1\# K_2),\,\chi_1\oplus\chi_2,\,\tau_{M_n}\big)
  \;=\; h\big(M_n(K_1),\,\chi_1,\,\tau_{M_n}\big) + h\big(M_n(K_2),\,\chi_2,\,\tau_{M_n}\big).
\]
\end{lemma}

\begin{proof}
Because $\tau(\mu)=1$, the connected-sum meridional annulus $A_\mu\cong S^1\times[0,1]$ in $E_{K_1\# K_2}=E_{K_1}\cup_{A_\mu}E_{K_2}$ lifts to a single contractible strip $\R\times[0,1]$ in $\widetilde{E}_{K_1\# K_2}$, so Mayer--Vietoris gives $A(K_1\# K_2)\cong A(K_1)\oplus A(K_2)$.

In $S^3_0(K_1\# K_2)$, attaching the zero-framed surgery solid torus across the complementary meridional annuli of $\partial E_{K_1}$ and $\partial E_{K_2}$ identifies $\partial E_{K_1}$ with $\partial E_{K_2}$ via the orientation-reversing diffeomorphism matching $\mu_1\mapsto\mu_2$ and $\lambda_1\mapsto -\lambda_2$. Form a smooth oriented $4$-dimensional cobordism $W_0$ from $M(K_1)\sqcup M(K_2)$ to $M(K_1\# K_2)$ by taking $([0,1]\times M(K_1))\sqcup([0,1]\times M(K_2))$, identifying the surgery solid tori $V_i\cong D^2\times S^1\subset\{1\}\times M(K_i)$ via the orientation-reversing map $(z,\theta)\mapsto(\bar{z},\theta)$ (which matches cores $\mu_1\mapsto\mu_2$ and reverses meridian disks $\lambda_1\mapsto -\lambda_2$), and rounding corners. Passing to the degree-$n$ cyclic cover $(W_0)_n$ gives an oriented cobordism from $M_n(K_1)\sqcup M_n(K_2)$ to $M_n(K_1\# K_2)$ obtained by gluing $[0,1]\times M_n(K_1)$ and $[0,1]\times M_n(K_2)$ along the single lifted solid torus $\widetilde{V}_n\cong D^2\times S^1$. Because $\chi_1$ and $\chi_2$ vanish on $[\tilde{\mu}_{n,i}]$, they vanish on $H_1(\widetilde{V}_n;\Z)=\Z\langle[\tilde{\mu}_n]\rangle$ and glue to a character $\tilde{\chi}$ on $(W_0)_n$ restricting to $\chi_1\oplus\chi_2$ on $M_n(K_1\# K_2)$. On $\widetilde{V}_n\simeq S^1$, both unitary systems $\alpha=\exp(2\pi i\tilde{\chi})u^{\tau_n}$ and $\alpha_0=u^{\tau_n}$ have holonomy $u\neq 1$, so $H_*(\widetilde{V}_n;\C_\alpha)=H_*(\widetilde{V}_n;\C_{\alpha_0})=0$. By Mayer--Vietoris, $H_2((W_0)_n;\C_\alpha)$ and $H_2((W_0)_n;\C_{\alpha_0})$ are generated entirely by the incoming boundary $M_n(K_1)\sqcup M_n(K_2)$, hence lie in the radical of the intersection form. Both twisted signatures of $(W_0)_n$ therefore vanish, and the cobordism formula proves additivity.
\end{proof}

\section{Non-surjective torsion projection and the limiting local form}\label{sec:limit}

Fix a prime $p\equiv 3\pmod{4}$ and a $p$-admissible monic irreducible polynomial $\delta\in F[t]$ satisfying~\eqref{eq:hyp}, where $F=\Q_p$ and $\OO=\Z_p$. For a knot $K$, let $A=H_1(\widetilde{M};\OO)$ and $V_F=A\otimes_\OO F$. Write $U=(V_F)_\delta=\ker\delta(T)^{m(K)}$ ($m(K)=m_{p,\delta}(K)$) for the generalized $\delta$-primary subspace of $V_F$, $P\colon V_F\twoheadrightarrow U$ for the $T$-equivariant primary projector along $\bigoplus_{\eta\neq\delta}(V_F)_\eta$, $D:=P(A)\subset U$, and $E:=U^*=\Hom_F(U,F)$. When $m(K)=0$, all of $U,D,E$ are zero and all statements hold trivially.

Because $A$ is presented by $tV-V^T$ over $\OO[t^{\pm 1}]$ and $\det(V-V^T)=\pm 1\not\equiv 0\pmod{p}$, the matrix $tV-V^T$ has nonzero determinant in the domain $\F_p[t^{\pm 1}]$ and is therefore injective both over $\OO[t^{\pm 1}]$ and over $\F_p[t^{\pm 1}]$. By the snake lemma applied to multiplication by $p$ on the free presentation, $A[p]=0$, so $A$ is $\OO$-torsion-free and embeds into $V_F$, while $\chi_{T|_U}(t)=\delta(t)^{m(K)}$ of degree $N=m(K)\deg\delta$. By the same inversion and conjugacy argument as in Step~3 of Proposition~\ref{prop:detection}, $\delta\in\OO[t]$ is monic with $\delta(0)=1\in\OO^\times$. Consequently both $T|_U$ and $T^{-1}|_U$ satisfy monic polynomials of degree $N$ over $\OO$, so if $z_i$ generate $A$ over $\OO[t^{\pm 1}]$, then the finitely many vectors $T^kPz_i$, $0\le k<N$, generate $D$ over $\OO$ by Cayley--Hamilton and the unit constant term. Thus $D\cong\OO^N$ is a full free $\OO$-lattice in $U$ without any hypothesis on the complementary primary factors of $A$.

Set $n_j=2p^j$ and $R_j=T^{n_j}-1$ for $j\ge 1$. All stage indices are positive, even when an auxiliary lower bound is zero.

\begin{lemma}\label{lem:sandwich}
Let $D_0$ be any finitely generated $\OO$-lattice spanning a finite-dimensional $F[T^{\pm 1}]$-module $U_0$ annihilated by a power of $\delta$. There exists an integer $a\ge 0$ such that
\begin{equation}\label{eq:sand}
  p^{j+a}D_0 \;\subseteq\; R_j D_0 \;\subseteq\; p^{j-a}D_0
  \qquad\text{for all }j\ge a.
\end{equation}
\end{lemma}

\begin{proof}
We may first replace $D_0$ by $D'_0=\sum_{i\in\Z} T^i D_0$. The monic annihilator with unit constant term shows as above that this is a stable lattice. If $p^dD'_0\subseteq D_0\subseteq D'_0$, applying $R_j$ shows that a bound for $D'_0$ gives one for $D_0$ with the constant increased by $d$. We therefore assume $TD_0=D_0$. The zero space is immediate.

Since $v_p(\delta(-1))>0$ and all roots of $\delta$ in $\overline{\Q}_p$ are Galois-conjugate, every root $\gamma$ of $\delta$ satisfies $v_p(\gamma+1)>0$. Thus $\delta(t)\equiv(t+1)^{\deg\delta}\pmod{p}$, so $T+1$ is nilpotent on $D_0/pD_0$. Choose $e\ge 0$ with $p^e\ge\rk_\OO D_0$; then $(T+1)^{p^e}\equiv T^{p^e}+1\equiv 0\pmod{p}$, whence $G:=T^{2p^e}\equiv(-1)^2=1\pmod{p}$ on $D_0$. For any endomorphism $H=1+pA_0$ of $D_0$, the binomial expansion gives
\[
  H^p-1 \;=\; p(H-1)\Big(1+\frac{p-1}{2}\,pA_0+\dots+p^{p-2}A_0^{p-1}\Big),
\]
where every term after $1$ in the second factor lies in $p\,\mathrm{End}_\OO(D_0)$ because $p\ge 3$ is an odd prime. Hence $H^p-1=p(H-1)C_H$ with $C_H\in\mathrm{Aut}_\OO(D_0)$ and $H^p\equiv 1\pmod{p}$. Inducting from $j=e$ gives $R_j D_0 = p^{j-e}(G-1)D_0$ for all $j\ge e$. Since $\delta\nmid t^{2p^e}-1$, the operator $G-1$ is invertible on $U_0$, so $p^{a_0}D_0\subseteq(G-1)D_0\subseteq D_0$ for some $a_0\ge 0$, and $a=e+a_0$ satisfies~\eqref{eq:sand}.
\end{proof}

Apply Lemma~\ref{lem:sandwich} to $D\subset U$ with constant $a\ge 0$, and set $H_j:=\Tor_\OO(A/R_j A)$ and $D_j:=D/R_j D$. Notice that $D_j$ is a finite abelian $p$-group of exponent dividing $p^{j+a}$ for $j\ge a$, whereas $A/R_j A$ may have positive free $\OO$-rank. Because $P(R_j A)=R_j D$, projection induces $\bar{P}_j\colon A/R_j A\twoheadrightarrow D_j$, and we define $q_j:=\bar{P}_j|_{H_j}\colon H_j\to D_j$.

\begin{lemma}\label{lem:projector}
There exist an integer $b\ge 0$ and an ordinary polynomial $f\in\OO[t]$ such that $f(T)=f(T^{-1})=p^b P$ as endomorphisms of $V_F$. Consequently $p^b D\subseteq A$, multiplication by $p^b$ induces a homomorphism $i_j\colon D_j\to H_j$ for every $j\ge a$, and
\begin{equation}\label{eq:qi-relations}
  q_j\circ i_j \;=\; p^b\,\mathrm{id}_{D_j},
  \qquad
  i_j\circ q_j \;=\; f(T)|_{H_j},
\end{equation}
where $f(T)|_{H_j}$ \textup{(}and its dual $f^*$ on $H_j^\vee=\Hom_\OO(H_j,F/\OO)$\textup{)} is self-adjoint with respect to $\lambda_{M_{n_j}}$.
\end{lemma}

\begin{proof}
Write the minimal polynomial of $T$ on $V_F$ as $m_T(t)=\delta(t)^\mu g_1(t)$ with $\gcd(\delta,g_1)=1$ in $F[t]$. Because $\delta$ is self-reciprocal, the monic minimal polynomial of $T^{-1}$ on $V_F$ has the form $\delta(t)^\mu g_2(t)$ with $\gcd(\delta,g_2)=1$ (if $\delta\mid g_2$, taking reciprocals gives $\delta\mid g_1$). Hence $G(t):=\mathrm{lcm}(g_1(t),g_2(t))$ is coprime to $\delta(t)^\mu$ in $F[t]$. By the Chinese remainder theorem in $F[t]$, choose $f_0\in F[t]$ with $f_0(t)\equiv 1\pmod{\delta(t)^\mu}$ and $f_0(t)\equiv 0\pmod{G(t)}$. Since $U=\ker\delta(T)^\mu=\ker\delta(T^{-1})^\mu$ and $\bigoplus_{\eta\neq\delta}(V_F)_\eta=\ker g_1(T)=\ker g_2(T^{-1})\subseteq\ker G(T)\cap\ker G(T^{-1})$, we have $f_0(T)=P=f_0(T^{-1})$ on $V_F$. Clearing the $p$-power denominators of the coefficients of $f_0$ by $p^b$ ($b\ge 0$) produces $f=p^b f_0\in\OO[t]$ with $f(T)=f(T^{-1})=p^b P$.

For $d\in D=P(A)$, we have $p^b d\in p^b P(A)=f(T)A\subseteq A$, and $p^b R_j D\subseteq R_j A$. Since $D_j$ is finite (annihilated by $p^{j+a}$), the image of $D_j\to A/R_j A$, $d+R_j D\mapsto p^b d+R_j A$, is $\OO$-torsion and therefore lands in $H_j$, defining $i_j\colon D_j\to H_j$ satisfying~\eqref{eq:qi-relations}. Because the deck transformation $T$ of $M_{n_j}$ is an orientation-preserving diffeomorphism, it is an isometry of the torsion linking pairing, so the adjoint of $T$ is $T^{-1}$ and the adjoint of $f(T)$ is $f(T^{-1})=f(T)$.
\end{proof}

Although $q_j\colon H_j\to D_j$ need not be surjective, its cokernel stabilizes and can be identified explicitly.

\begin{proposition}\label{prop:cokernel}
In the finite-dimensional $F$-vector space $V_F$, the descending subspaces $R_j V_F$ \textup{(}since $R_j\mid R_{j+1}$ in $F[t]$\textup{)} stabilize for all $j\ge j_0$ to an $F[T^{\pm 1}]$-subspace $W\supseteq U$. For every $j\ge j_0$,
\[
  H_j \;=\; (A\cap W)/R_j A
  \qquad\text{and}\qquad
  \coker(q_j) \;\cong\; D/P(A\cap W),
\]
a fixed finite abelian $p$-group independent of $j$ whose exponent $p^e$ satisfies $0\le e\le b$.
\end{proposition}

\begin{proof}
An element $z\in A$ represents a torsion class in $A/R_j A$ if and only if $p^m z\in R_j A$ for some $m\ge 0$, which since $A\hookrightarrow V_F$ holds if and only if $z\in A\cap R_j V_F = A\cap W$ (for $j\ge j_0$). Thus $H_j=(A\cap W)/R_j A$. Since $R_j$ is invertible on $U$, $U=R_j U\subseteq R_j V_F=W$, and therefore $p^b D=f(T)A\subseteq A\cap U\subseteq A\cap W$, which implies $p^b D\subseteq P(A\cap W)\subseteq D$. There is no extra lower bound on $j$. Indeed $R_j A\subseteq A\cap W$ for every $j\ge j_0$, so $R_jD=P(R_jA)\subseteq P(A\cap W)$. Thus $\im(q_j)=P(A\cap W)/R_jD$ and the claimed cokernel and exponent follow.
\end{proof}

Set $\Lambda:=p^a D^*\subset E=U^*$, where $D^*=\Hom_\OO(D,\OO)$. For $x\in\Lambda$ and $j\ge a$,~\eqref{eq:sand} gives $x(P(R_j A))=x(R_j D)\subseteq p^a\cdot p^{j-a}\OO=p^j\OO$. Hence $\tilde{F}_j(x)\colon H_1(M_{n_j};\OO)\to F/\OO$, defined via~\eqref{eq:cover-split} to vanish on $[\tilde{\mu}_{n_j}]$ and send $z+R_j A\mapsto p^{-j}x(P(z))\bmod\OO$, is a well-defined character of order dividing $p^j$. Write $F_j(x):=\tilde{F}_j(x)|_{H_j}\in H_j^\vee$, and choose symmetric integral bilinear forms $B_j\in\Bil_\OO(\Lambda)$ lifting the cup--Bockstein pairings on a fixed $\OO$-basis of $\Lambda$:
\begin{equation}\label{eq:Bj-def}
  \lambda_{M_{n_j}}\big(\tilde{F}_j(x),\,\tilde{F}_j(y)\big)
  \;=\; \lambda_{M_{n_j}}\big(F_j(x),\,F_j(y)\big)
  \;\equiv\; p^{-j}B_j(x,y) \pmod{\OO}
  \qquad (x,y\in\Lambda).
\end{equation}
Under the degree-$p$ covering map $p_{j+1,j}\colon M_{n_{j+1}}\to M_{n_j}$, equation~\eqref{eq:cover-split} gives $p_{j+1,j}^*(\tilde{F}_j(x))=p\,\tilde{F}_{j+1}(x)$ on the full homology group $H_1(M_{n_{j+1}};\OO)$. Degree-$p$ scaling of $\lambda$ yields
\[
  p^2\cdot p^{-(j+1)}B_{j+1}(x,y) \;\equiv\; p\cdot p^{-j}B_j(x,y) \pmod{\OO},
\]
so $B_{j+1}(x,y)\equiv B_j(x,y)\pmod{p^{j-1}\OO}$ for all $x,y\in\Lambda$ and $j\ge\max(a,1)$. Consequently the sequence $(B_j)$ converges in $\Bil_\OO(\Lambda)$ to a symmetric bilinear form $B=\lim_{j\to\infty}B_j$ satisfying
\begin{equation}\label{eq:rate}
  B - B_j \;\in\; p^{j-1}\Bil_\OO(\Lambda)
  \qquad\text{for all }j\ge\max(a,1).
\end{equation}
Extend $B$ bilinearly to $E=\Lambda\otimes_\OO F$. Because deck translation $T$ preserves $\lambda_{M_{n_j}}$, the dual operator $S\colon E\to E$, $(Sx)(u)=x(Tu)$ (which has characteristic polynomial $\delta(t)^{m(K)}$), satisfies $B_j(Sx,Sy)\equiv B_j(x,y)\pmod{p^j\OO}$ on $\Lambda$, so $S$ is an isometry of $(E,B)$.

\begin{lemma}\label{lem:perfect}
For every primitive vector $x\in\Lambda\setminus p\Lambda$ and every $j>\max(a,j_0,3a+b+e)$, there exists $y_j\in\Lambda$ such that $v_p(B_j(x,y_j))\le 3a+b+e\le 3a+2b$. Consequently, the limiting symmetric bilinear form $B$ on $E$ is nonsingular.
\end{lemma}

\begin{proof}
Before pulling back along $q_j\colon H_j\to D_j$, each $y\in\Lambda=p^a D^*$ defines $\bar{y}_j\in D_j^\vee$ by $\bar{y}_j(d+R_j D)=p^{-j}y(d)\bmod\OO$, with $F_j(y)=q_j^*(\bar{y}_j)$. Because $D$ is free over $\OO$ and $p^{j+a}D\subseteq R_j D\subseteq p^{j-a}D$, the map $y\mapsto\bar{y}_j$ surjects $\Lambda$ onto $D_j^\vee[p^{j-a}]$, which contains $p^{2a}D_j^\vee$ since $D_j^\vee$ has exponent dividing $p^{j+a}$.

Let $x=p^a\ell\in\Lambda\setminus p\Lambda$ be primitive, so $\ell\colon D\twoheadrightarrow\OO$ is surjective and $\bar{x}_j\in D_j^\vee$ has exact order $p^{j-a}$. By Proposition~\ref{prop:cokernel}, $\ker(q_j^*)=(\coker q_j)^\vee$ has exponent $p^e$ ($e\le b$; alternatively $i_j^* q_j^*=p^b$ directly gives exponent dividing $p^b$ without Proposition~\ref{prop:cokernel}). Hence $F_j(x)=q_j^*(\bar{x}_j)\in H_j^\vee$ has order $p^{r_j}$ with $r_j\ge j-a-e$. Since $\lambda_{M_{n_j}}$ is a perfect pairing on the finite $p$-group $H_j^\vee$, there exists $z\in H_j^\vee$ such that $\lambda_{M_{n_j}}(F_j(x),z)=p^{-r_j}\bmod\OO$. Now consider $w:=p^{2a}f^*(z)=q_j^*(p^{2a}i_j^*(z))\in H_j^\vee$. Because $p^{2a}i_j^*(z)\in p^{2a}D_j^\vee\subseteq\{\bar{y}_j : y\in\Lambda\}$, there exists $y_j\in\Lambda$ with $F_j(y_j)=w$. Using self-adjointness of $f^*$ and $f^* F_j(x)=q_j^* i_j^* q_j^*(\bar{x}_j)=p^b F_j(x)$, we obtain
\[
  p^{-j}B_j(x,y_j)
  \;\equiv\; \lambda_{M_{n_j}}\big(F_j(x),\,p^{2a}f^*(z)\big)
  \;=\; p^{2a}\lambda_{M_{n_j}}\big(f^* F_j(x),\,z\big)
  \;=\; p^{2a+b-r_j} \pmod{\OO}.
\]
Since $j>3a+b+e$ implies $r_j-2a-b\ge j-3a-b-e\ge 1$, the right-hand side is nonzero in $F/\OO$ of valuation $2a+b-r_j\le -1$, forcing $v_p(B_j(x,y_j))=j+2a+b-r_j\le 3a+b+e\le 3a+2b$. If $\ker B\neq 0$, scaling a nonzero radical vector produces a primitive $x\in\Lambda\setminus p\Lambda$ with $B(x,\cdot)=0$; then for $j>\max(a,j_0,3a+b+e+1)$, equation~\eqref{eq:rate} gives $v_p(B_j(x,y_j))=v_p(B_j(x,y_j)-B(x,y_j))\ge j-1 > 3a+b+e$, a contradiction.
\end{proof}

\section{Growing characters, slice disk extension, and deck-invariant cancellation}\label{sec:disk-cancel}

Set $k_j:=\lfloor 3j/4\rfloor$ and $s_j:=2k_j-j$, so that both $j-k_j=\lceil j/4\rceil\to\infty$ and $s_j\to\infty$ as $j\to\infty$. For $j\ge a$ and $x\in p^{-(j-k_j)}\Lambda\subset E$, define the full character $\chi_j(x)\colon H_1(M_{n_j};\OO)\to F/\OO$ via~\eqref{eq:cover-split} to vanish on $[\tilde{\mu}_{n_j}]$ and send $z+R_j A\mapsto p^{-k_j}x(P(z))\bmod\OO$ (note $p^{j-k_j}x\in\Lambda$, so $\chi_j(x)=\tilde{F}_j(p^{j-k_j}x)$ has order dividing $p^j$). Set
\[
  h_j(x) \;:=\; h\big(M_{n_j},\,\chi_j(x),\,\tau_{M_{n_j}}\big) \;\in\; \Q
  \qquad\big(x\in p^{-(j-k_j)}\Lambda,\ j\ge a\big),
\]
and extend $h_j$ by $0$ outside $p^{-(j-k_j)}\Lambda$ and for $j<a$. Note that we never compare $h_j$ and $h_{j+1}$ by cover pullback (which would replace $u$ by $u^p$); pullback was used exclusively for the untwisted linking forms $B_j$ in Section~\ref{sec:limit}. At each stage $j$, the map $x\mapsto\chi_j(x)$ on the compact open lattice $p^{-(j-k_j)}\Lambda$ has open kernel $p^{k_j}D^*$, so $h_j\colon E\to\Q$ is locally constant with $h_j(0)=0$.

Given a finite-dimensional $F$-vector space $V_0$, we write $f_j(x)\simeq g_j(x)$ on $V_0$ to mean that the equality holds \emph{eventually uniformly on compact sets}: for every compact subset $C\subset V_0$, there exists $J_C$ such that $f_j(x)=g_j(x)$ for all $j\ge J_C$ and all $x\in C$. Continuous ($F$-linear) maps preserve compact sets and hence preserve $\simeq$.

\begin{lemma}\label{lem:diag}
On $E$, the defect functions satisfy
\begin{equation}\label{eq:scaled}
  h_j(x) \bmod \Z \;\simeq\; c\,p^{-s_j}B(x,x) \bmod \OO.
\end{equation}
Under connected sum $K=K_1\# K_2$, the triples $(E,B,S)$ sum orthogonally and $h_j^{K_1\# K_2}(x_1,x_2)\simeq h_j^{K_1}(x_1)+h_j^{K_2}(x_2)$ on $E(K_1)\oplus E(K_2)$.
\end{lemma}

\begin{proof}
Any compact set $C\subset E$ lies in $p^{-d}\Lambda$ for some integer $d\ge 0$. For $j\ge a$ with $j-k_j\ge d$, every $x\in C$ satisfies $y:=p^{j-k_j}x\in p^{j-k_j-d}\Lambda\subseteq\Lambda$, and Lemma~\ref{lem:frac} together with~\eqref{eq:Bj-def} gives
\[
  h_j(x)\bmod\Z \;=\; c\,\lambda_{M_{n_j}}\big(\tilde{F}_j(y),\tilde{F}_j(y)\big)
  \;=\; c\,p^{-j}B_j(y,y)\bmod\OO \;=\; c\,p^{-s_j}B_j(x,x)\bmod\OO.
\]
By~\eqref{eq:rate}, $p^{-s_j}(B(x,x)-B_j(x,x)) = p^{-j}(B(y,y)-B_j(y,y))$ has $p$-adic valuation at least $-j+(j-1)+2(j-k_j-d)=2(j-k_j)-1-2d\to\infty$, which is nonnegative for all large $j$, establishing~\eqref{eq:scaled}. Because $c\in\{\pm 2\}\subset\OO^\times$ and $s_j\to\infty$, equation~\eqref{eq:scaled} determines $B(x,x)$ uniquely for every $x\in E$, and hence determines $B$ by polarization. The formula for $\chi_j$ agrees for any two choices of $a$ once the compact set lies in both domains, so $B$ is independent of $a$ as well. Lemma~\ref{lem:sum} gives $h_j^{K_1\# K_2}(x_1,x_2)\simeq h_j^{K_1}(x_1)+h_j^{K_2}(x_2)$, from which orthogonal additivity of $B$ follows by uniqueness.
\end{proof}

\begin{proposition}\label{prop:vanish}
If $K\subset S^3$ is topologically locally flat slice, then $(E,B)$ admits an $S$-invariant Lagrangian subspace $L=L^\perp$ such that $h_j|_L\simeq 0$.
\end{proposition}

\begin{proof}
Fix a properly embedded locally flat slice disk $D_{\mathrm{slice}}\subset B^4$ for $K$. By~\cite[Theorem~5.14]{FNOP2024}, $D_{\mathrm{slice}}$ admits a normal vector bundle, necessarily trivial over the disk; because a parallel push-off of $D_{\mathrm{slice}}$ is disjoint from $D_{\mathrm{slice}}$, the induced boundary trivialization along $K$ has linking number zero with $K$. Thus the compact disk exterior $X:=B^4\setminus\operatorname{int}\nu(D_{\mathrm{slice}})$ is a compact oriented topological $4$-manifold with $\partial X = S^3_0(K) = M$. By Mayer--Vietoris, $H_1(X;\Z)\cong\Z$ generated by $\mu_K$ and $H_i(X;\Z)=0$ for $i\ge 2$; hence $\tau_M$ extends to an isomorphism $\tau_X\colon H_1(X;\Z)\xrightarrow{\sim}\Z$, and each $n$-fold cyclic cover $X_n\to X$ is connected with $\partial X_n=M_n$. By~\cite[Theorem~3.16]{FNOP2024}, $X$ has the homotopy type of a finite CW complex $K_X$.

\emph{Step 1: Generic acyclicity and half-dimensional image.} For any field $\kappa$, the equivariant cellular chain complex $C_*(\widetilde{K}_X;\kappa)$ is a finite complex of finitely generated free $\kappa[t^{\pm 1}]$-modules whose specialization at $t=1$ computes $H_*(X;\kappa)$ ($\dim_\kappa H_0=\dim_\kappa H_1=1$, $H_{\ge 2}=0$). Over the fraction field $\kappa(t)$, differential ranks are at least their ranks at $t=1$, and since $\widetilde{K}_X$ is connected we have $H_0(\widetilde{K}_X;\kappa)\cong\kappa[t^{\pm 1}]/(t-1)$, which vanishes over $\kappa(t)$. Thus $\rk_{\kappa(t)}\partial_1 = \rk_\kappa\partial_1(1)+1$, exhausting the single remaining dimension in degree~$1$ and forcing $H_i(X;\kappa(t)_{\tau_X})=0$ for all $i\ge 0$. In particular, for $\kappa=F$, all $H_i(\widetilde{X};F)$ are finitely generated torsion modules over the PID $R=F[t^{\pm 1}]$.

Write $X_i=(H_i(\widetilde{X};F))_\delta$ and $Y_i=(H_i(\widetilde{X},\widetilde{M};F))_\delta$. By twisted Poincar\'e--Lefschetz duality~\cite[Appendix~A, Theorems~A.15--A.16]{FNOP2024} and the universal coefficient theorem over the PID $R$, $H_i(\widetilde{X},\widetilde{M};F)\cong\overline{H^{4-i}(X;R_{\tau_X})}\cong\overline{\Ext^1_R(H_{3-i}(\widetilde{X};F),R)}$ for $i\in\{1,2\}$ (since $H_{4-i}(\widetilde{X};F)$ is $R$-torsion). Because $\delta$ is self-reciprocal up to a Laurent unit, taking $\delta$-primary parts gives $\dim_F Y_2=\dim_F X_1$ and $\dim_F Y_1=\dim_F X_2$. Here $R_{\tau_X}$ denotes the local system defined by abelianization. The bar implements $t\mapsto t^{-1}$. The equality of dimensions follows on each cyclic summand from $\Ext^1_R(R/(d),R)\cong R/(d)$. On the $3$-manifold $M$, both $H_0$ and $H_1$ of the infinite cover are $R$-torsion. Euler characteristic zero and the vanishing of $H_3$ of this connected noncompact cover give torsion also for $H_2$. Hence $H_2(\widetilde{M};F)\cong\overline{\Ext^1_R(H_0(\widetilde{M};F),R)}$ is supported at $t-1$, where $\delta(1)\neq 0$, so $(H_2(\widetilde{M};F))_\delta=0=(H_0(\widetilde{M};F))_\delta$. The localized long exact sequence of $(X,M)$ is therefore
\[
  0 \longrightarrow X_2 \longrightarrow Y_2 \longrightarrow U \xrightarrow{\;a\;} X_1 \longrightarrow Y_1 \longrightarrow 0,
\]
giving $\dim_F\ker a = \dim_F Y_2 - \dim_F X_2 = \dim_F X_1 - \dim_F X_2 = \dim_F\im a$. Hence $L:=\Ann(\ker a)\subset E=U^*$ is $S$-invariant of dimension $\frac{1}{2}\dim_F E$.

\emph{Step 2: Uniform extension on compact sets.} Fix once and for all a single (not necessarily $S$-equivariant) $F$-linear extension operator $s\colon L=(\im a)^*\to X_1^*$ such that $(sx)(a(u))=x(u)$ for all $x\in L$ and $u\in U$, extended by zero on complementary primary components of $H_1(\widetilde{X};F)$. Since $K_X$ is a finite CW complex and $\OO[t^{\pm 1}]$ is Noetherian, $H_1(\widetilde{X};\OO)$ is finitely generated over $\OO[t^{\pm 1}]$, so its image $D_X:=P_X(H_1(\widetilde{X};\OO))\subset X_1$ under rationalization and $\delta$-primary projection $P_X$ is a full free $\OO$-lattice in $X_1$, satisfying Lemma~\ref{lem:sandwich} with some constant $a_X\ge 0$. For any compact subset $C\subset L$, enlarge the eventual threshold so that $C\subseteq p^{-(j-k_j)}\Lambda$. Then continuity of $s$ and finite $\OO$-generation of $D_X$ supply a single integer $d_C\ge 0$ such that $(sx)(D_X)\subseteq p^{-d_C}\OO$ for all $x\in C$. Whenever $j\ge\max(a,a_X)$ satisfies $j-a_X-k_j-d_C\ge 0$ (which holds for all $j\ge J_C$ since $j-k_j\to\infty$), we have $p^{-k_j}(sx)(R_j D_X)\subseteq p^{j-a_X-k_j-d_C}\OO\subseteq\OO$. By the cover exact sequence $H_1(X_{n_j};\OO)=\OO\langle[\tilde{\mu}_{n_j}]\rangle\oplus H_1(\widetilde{X};\OO)/R_j H_1(\widetilde{X};\OO)$, sending $[\tilde{\mu}_{n_j}]\mapsto 0$ and $\bar{w}\mapsto p^{-k_j}(sx)(P_X(w))\bmod\OO$ defines a finite $p$-power character $\tilde{\chi}_j(x)$ on $X_{n_j}$ (of order dividing $p^{k_j+d_C}$, possibly larger than the boundary order). Because $P_X\circ a_{\mathrm{int}}=a\circ P$ on $A\to H_1(\widetilde{X};\OO)$, the restriction of $\tilde{\chi}_j(x)$ to $\partial X_{n_j}=M_{n_j}$ is identically $\chi_j(x)$ on all of $H_1(M_{n_j};\OO)$.

\emph{Step 3: Twisted acyclicity of $X_{n_j}$ and isotropy.} Let $n=n_j=2p^j$ and let $\theta\colon H_1(X_n;\Z)\to\frac{1}{p^m}\Z/\Z$ with $m\ge1$ be any finite $p$-power character on $X_n$ (taking $\theta=\tilde{\chi}_j(x)$ or $\theta=0$). View $\widetilde{K}_X$ as the infinite cyclic cover of the $n$-sheeted finite CW cover $K_{X,n}\simeq X_n$, with deck generator $w=t^n$ corresponding to primitive time $\tau_n$ upstairs. Because $\F_p[t^{\pm 1}]$ is finite and integral over $\F_p[w^{\pm 1}]$, localizing $\F_p[t^{\pm 1}]$ at $\F_p[w^{\pm 1}]\setminus\{0\}$ yields an integral domain finite-dimensional over $\F_p(w)$, hence the full fraction field $\F_p(t)$ (even though $p\mid n$). By Step~1 with $\kappa=\F_p$, the untwisted equivariant cellular complex $C_*(\widetilde{K}_X;\F_p)\otimes_{\F_p[w^{\pm 1}]}\F_p(w)$ is acyclic in all degrees, so its boundary matrices $\bar{M}_i(w)$ over $\F_p[w^{\pm 1}]$ have ranks $\bar{r}_i$ satisfying $\bar{r}_i+\bar{r}_{i+1}=\rk C_i(K_{X,n})$ for every $i\ge 0$, witnessed by $\bar{r}_i\times\bar{r}_i$ minors $\bar{P}_i(w)\in\F_p[w^{\pm 1}]\setminus\{0\}$.

In the cyclotomic integer ring $\Z[\zeta]$ ($\zeta=e^{2\pi i/p^m}$, using $m=1$ for the zero character), the $(\theta,\tau_n)$-twisted cellular boundary matrices $M_i^\theta(w)$ over $\Z[\zeta][w^{\pm 1}]$ reduce modulo the prime ideal $(1-\zeta)$ lying above $p$ (under which $\zeta\equiv 1$ and $\Z[\zeta]/(1-\zeta)\cong\F_p$) directly to $\bar{M}_i(w)$. Hence the corresponding $\bar{r}_i\times\bar{r}_i$ minor $P_i^\theta(w)\in\Z[\zeta][w^{\pm 1}]$ reduces to $\bar{P}_i(w)\neq 0$ and is a nonzero Laurent polynomial over $\Q(\zeta)$. Because $u\in S^1$ is transcendental over $\Q$ (and thus over $\Q(\zeta)$), $P_i^\theta(u)\neq 0$ for every $i\ge 1$. Consequently $\rk_\C M_i^\theta(u)\ge\bar{r}_i$, which by $\bar{r}_i+\bar{r}_{i+1}=\rk C_i(K_{X,n})$ forces $H_i(X_n;\C_{\exp(2\pi i\theta)u^{\tau_n}})=0$ in all degrees $i\ge 0$. In particular $H_2$ vanishes for both $\theta=\tilde{\chi}_j(x)$ and $\theta=0$, so topological filling invariance of $h$ gives $h_j(x)=0$ for all $x\in C$ and $j\ge J_C$; that is, $h_j|_L\simeq 0$. Finally, Lemma~\ref{lem:diag} implies $c\,p^{-s_j}B(x,x)\in\OO$ for arbitrarily large $s_j$, forcing $B(x,x)=0$ on $L$; by polarization, nonsingularity of $B$ (Lemma~\ref{lem:perfect}), and $\dim_F L=\frac{1}{2}\dim_F E$, we conclude that $L=L^\perp$.
\end{proof}

For clarity, all choices for the tower are made for a fixed knot and pair. An oriented isotopy preserves the peripheral slopes and the primitive class, inducing the required maps on the covers. A choice of lift of the infinite cover differs from any other by a power of $T$. The induced deck maps preserve the oriented pairings, the distinguished core class and the defect by naturality, so they identify the resulting data. The projector is canonical on the rational primary decomposition. The polynomial, its denominator and the extension operator enter only the estimates or the vanishing proof. Changing the matrix lifts $B_j$ changes them by multiples of $p^j$ on the lattice. No independence of the common phase $u$ is needed.
We now formalize the deck-invariant cancellation mechanism.

\begin{definition}\label{def:delta-space}
Fix $(p,\delta,c,(s_j)_{j\ge 1})$ as above. A \emph{lifted $\delta$-space} of length $\ell(\mathcal{E})=\ell\in\Z_{\ge 0}$ is a quadruple $\mathcal{E}=(E,B,S,(h_j)_{j\ge 1})$ consisting of a finite-dimensional $F$-vector space $E$, a nonsingular symmetric bilinear form $B$ on $E$, a $B$-isometry $S\colon E\to E$ with characteristic polynomial $\delta(t)^\ell$, and locally constant functions $h_j\colon E\to\Q$ with $h_j(0)=0$ satisfying~\eqref{eq:scaled}. Orthogonal sums add $(E,B,S)$ and add $h_j$; negation sets $-\mathcal{E}=(E,-B,S,(-h_j)_{j\ge 1})$ (retaining $S$). An isomorphism $\mathcal{E}\to\mathcal{E}'$ is an $F$-linear isometry $\phi\colon(E,B)\xrightarrow{\sim}(E',B')$ with $\phi\circ S=S'\circ\phi$ and $h'_j\circ\phi\simeq h_j$. We call $\mathcal{E}$ \emph{metabolic} if $(E,B)$ contains an $S$-invariant Lagrangian $L=L^\perp$ with $h_j|_L\simeq 0$.
\end{definition}

Because $\delta$ is irreducible in $F[t]$, every $S$-invariant subquotient of $E$ has characteristic polynomial $\delta^{\ell'}$ for some $0\le\ell'\le\ell$. For $v\in E$, write $(\Delta_v f)(x)=f(x+v)-f(x)$.

\begin{lemma}\label{lem:orbit-diff}
Let $\mathcal{E}=(E,B,S,(h_j))$ be a lifted $\delta$-space and $v\in E$. If $\Delta_v^k h_j\simeq 0$ on $E$ for some integer $k\ge 1$, then $v=0$.
\end{lemma}

\begin{proof}
Given any compact set $C\subset E$, its enlargement $\widetilde{C}:=C+\Z_p v\subset E$ is compact because $\Z_p$ is compact. Choose $J_{\widetilde{C}}$ so that $(\Delta_v^k h_j)(y)=0$ for all $j\ge J_{\widetilde{C}}$ and all $y\in\widetilde{C}$. Fixing $j\ge J_{\widetilde{C}}$ and $x\in C$, we have $x+nv\in\widetilde{C}$ for every $n\in\Z$, so the sequence $n\mapsto h_j(x+nv)\in\Q$ has identically vanishing $k$-th forward difference on $\Z$ and is therefore a polynomial in $n$ over $\Q$ of degree $<k$. Since $h_j$ is locally constant and $\widetilde{C}$ is compact, $h_j(\widetilde{C})\subset\Q$ is finite; a rational polynomial taking finitely many values on $\Z$ is constant. Hence $h_j(x+v)=h_j(x)$ for all $x\in C$ and $j\ge J_{\widetilde{C}}$, meaning $\Delta_v h_j\simeq 0$ on $E$. Reducing modulo $\Z$ and applying~\eqref{eq:scaled} gives $c\,p^{-s_j}(2B(x,v)+B(v,v))\in\OO$ for all large $j$, forcing $2B(x,v)+B(v,v)=0$ for all $x\in E$ as $s_j\to\infty$. Taking $x=0$ gives $B(v,v)=0$, and nonsingularity of $B$ gives $v=0$.
\end{proof}

Consider two deck-invariant reduction operations on a nonzero lifted $\delta$-space $\mathcal{E}$ with underlying data $(E,B,S,(h_j))$:
\begin{enumerate}
  \item[\textup{(R1)}] If $U_0\subseteq E$ is a nonzero $S$-invariant isotropic subspace ($U_0\subseteq U_0^\perp$) such that $h_j(x+u)\simeq h_j(x)$ on $U_0^\perp\times U_0$, replace $\mathcal{E}$ by $\bar{\mathcal{E}}=(U_0^\perp/U_0,\bar{B},\bar{S},(\bar{h}_j))$, where $\bar{h}_j:=h_j\circ\sigma$ for any fixed $F$-linear section $\sigma\colon U_0^\perp/U_0\to U_0^\perp$ (different choices agree up to $\simeq$). This reduces $\ell(\mathcal{E})$ by the positive even integer $2\dim_F U_0/\deg\delta$.
  \item[\textup{(R2)}] If $E=E_1\oplus E_2$ is an orthogonal sum of nonzero $S$-invariant nonsingular subspaces such that $h_j(x_1+x_2)\simeq h_j(x_1)+h_j(x_2)$ on $E_1\times E_2$, replace $\mathcal{E}$ by the two pieces $\mathcal{E}_1$ and $\mathcal{E}_2$ with restricted functions, partitioning $\ell(\mathcal{E})=\ell(\mathcal{E}_1)+\ell(\mathcal{E}_2)$.
\end{enumerate}
Both operations preserve metabolicity of any containing orthogonal sum $\mathcal{E}\oplus\mathcal{F}$: for~(R2) the same Lagrangian $L$ works, while for~(R1) setting $\widetilde{U}_0=U_0\oplus 0\subseteq E\oplus F'$ gives
\[
  \big((L\cap\widetilde{U}_0^\perp)+\widetilde{U}_0\big)^\perp
  \;=\; (L+\widetilde{U}_0)\cap\widetilde{U}_0^\perp
  \;=\; (L\cap\widetilde{U}_0^\perp)+\widetilde{U}_0
\]
by the modular law, so the image $\bar{L}$ of $L\cap\widetilde{U}_0^\perp$ in $(U_0^\perp/U_0)\oplus F'$ is an $(\bar{S}\oplus S')$-invariant Lagrangian, and any $F$-linear lift $\bar{L}\to L\cap\widetilde{U}_0^\perp$ transports compact-uniform vanishing. Iterating~(R1) and~(R2) and discarding zero spaces terminates by strict decrease of the sum of squares of dimensions in a finite list of nonzero \emph{irreducible} lifted $\delta$-spaces (admitting neither~(R1) nor~(R2)).

\begin{theorem}\label{thm:matching}
Let $\mathcal{E}_1,\dots,\mathcal{E}_r$ be irreducible nonzero lifted $\delta$-spaces. If $\bigoplus_{i=1}^r\mathcal{E}_i$ is metabolic, then there exist a fixed-point-free involution $i\mapsto i^*$ of $\{1,\dots,r\}$ and isomorphisms $\phi_i\colon\mathcal{E}_i\xrightarrow{\sim}-\mathcal{E}_{i^*}$ with $\phi_{i^*}=\phi_i^{-1}$ for all $i$.
\end{theorem}

\begin{proof}
If $r=0$ the assertion is vacuous. Suppose $r\ge 1$, let $L=L^\perp\subseteq\bigoplus_{i=1}^r E_i$ witness metabolicity, and write $\pi_i$ for projection to $E_i$. In $E_i$, the $S_i$-invariant isotropic subspace $U_0:=L\cap E_i$ satisfies $U_0^{\perp_{E_i}}=\pi_i(L)$. Choosing an $F$-linear right inverse $\rho_i\colon\pi_i(L)\to L$ of $\pi_i|_L$, for $(x,u)\in\pi_i(L)\times U_0$ both $\rho_i(x)$ and $\rho_i(x)+u$ lie in $L$, so subtracting the sum vanishing identities yields $h_{i,j}(x+u)-h_{i,j}(x)\simeq 0$ on $U_0^{\perp_{E_i}}\times U_0$. Irreducibility of $\mathcal{E}_i$ under~(R1) forces $L\cap E_i=0$ and $\pi_i(L)=E_i$. If $r=1$, this gives $L=E_1=E_1^\perp$, contradicting $E_1\neq 0$; hence $r\ge 2$.

For $k\neq i$, define the $S_i$-invariant subspaces $W_{ik}:=\pi_i(L\cap\ker\pi_k)$ and $P_{ik}:=\pi_i(L\cap(E_i\oplus E_k))$ of $E_i$. Since $(L\cap\ker\pi_k)^\perp=L+E_k$ in $\bigoplus_m E_m$, intersecting with $E_i$ yields $W_{ik}^{\perp_{E_i}}=P_{ik}$. If $v\in\bigcap_{k\neq i}W_{ik}$, choose $w_k\in L\cap\ker\pi_k$ with $\pi_i(w_k)=v$ for each $k\neq i$; applying $\prod_{k\neq i}\Delta_{w_k}$ to $\sum_m h_{m,j}\circ\pi_m$ along $\rho_i(x)+\sum_{k\in S}w_k\in L$ ($x\in E_i$) annihilates every coordinate $m\neq i$ and leaves $\Delta_v^{r-1}h_{i,j}(x)\simeq 0$ on $E_i$, forcing $v=0$ by Lemma~\ref{lem:orbit-diff}.

Consequently $\sum_{k\neq i}P_{ik}=(\bigcap_{k\neq i}W_{ik})^{\perp_{E_i}}=E_i$. Because $L\cap E_k=0$, for each $u\in P_{ik}$ there is a unique $t=\phi_{ik}(u)\in P_{ki}$ with $u+\phi_{ik}(u)\in L\cap(E_i\oplus E_k)$, defining an $F$-linear isomorphism $\phi_{ik}\colon P_{ik}\xrightarrow{\sim}P_{ki}$ intertwining $S_i$ and $S_k$. For distinct $k,k'\neq i$, isotropy of $L$ applied to $u+\phi_{ik}(u)$ and $u'+\phi_{ik'}(u')$ gives $B_i(u,u')=0$; because the pairwise orthogonal subspaces $P_{ik}$ span the nonsingular space $(E_i,B_i)$, their sum $E_i=\bigoplus_{k\neq i}P_{ik}$ is orthogonal direct and each $P_{ik}$ is nonsingular. Moreover, summing $z_k=u_k+\phi_{ik}(u_k)\in L$ over $k\neq i$ and subtracting the individual vanishing identities $h_{i,j}(u_k)+h_{k,j}(\phi_{ik}(u_k))\simeq 0$ yields $h_{i,j}(\sum_{k\neq i}u_k)\simeq\sum_{k\neq i}h_{i,j}(u_k)$ on $\prod_{k\neq i}P_{ik}$. By irreducibility of $\mathcal{E}_i$ under~(R2), exactly one summand $P_{i,i^*}$ ($i^*\neq i$) is nonzero, so $P_{i,i^*}=E_i$. Then $P_{i^*,i}=\phi_{i,i^*}(E_i)\neq 0$, so the same decomposition at $i^*$ gives $P_{i^*,i}=E_{i^*}$, $(i^*)^*=i$, and $\phi_i:=\phi_{i,i^*}\colon\mathcal{E}_i\xrightarrow{\sim}-\mathcal{E}_{i^*}$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:local-main}--\ref{thm:order-four}, Corollary~\ref{cor:nonsplitting}, and~\eqref{eq:genus-bound}]
Assign to each irreducible nonzero lifted $\delta$-space $\mathcal{E}_0=(E_0,B_0,S_0,(h_{0,j}))$ of length $\ell=\ell(\mathcal{E}_0)$ the weight $w(\mathcal{E}_0):=0$ if $\ell$ is even and $w(\mathcal{E}_0):=\varepsilon_{\Q_p}(B_0)\in\{\pm 1\}$ if $\ell$ is odd. By Lemma~\ref{lem:local-hasse}(b) and~\eqref{eq:hyp}, $v_p(\det B_0)\equiv v_p(\delta(1)^\ell\delta(-1)^\ell)\equiv\ell\pmod{2}$; hence when $\ell$ is odd, Lemma~\ref{lem:local-hasse}(a) for $p\equiv 3\pmod{4}$ gives $\varepsilon_{\Q_p}(-B_0)=-\varepsilon_{\Q_p}(B_0)$ since $(-1)^{v_p(\det B_0)}=-1$, so $w(-\mathcal{E}_0)=-w(\mathcal{E}_0)$ in all cases.

For any lifted $\delta$-space $\mathcal{E}$, reduce $\mathcal{E}$ to irreducibles $\mathcal{E}_1,\dots,\mathcal{E}_r$ and put $I(\mathcal{E}):=\sum_{i=1}^r w(\mathcal{E}_i)\in\Z$. To see that $I(\mathcal{E})$ does not depend on the reduction choices, observe that $\mathcal{E}\oplus(-\mathcal{E})$ is metabolic via the diagonal $\{(x,x):x\in E\}$; running one reduction on $\mathcal{E}$ and the negated second reduction on $-\mathcal{E}$ produces a metabolic sum of irreducibles whose weights sum to zero by Theorem~\ref{thm:matching}. Likewise, isomorphic spaces have the same $I$ via the graph of the isomorphism, $I(\mathcal{E}\oplus\mathcal{F})=I(\mathcal{E})+I(\mathcal{F})$ by reducing summands separately, and $I(\mathcal{E})=0$ whenever $\mathcal{E}$ is metabolic. Because~(R1) lowers total length by a positive even integer and~(R2) preserves total length, while $|w(\mathcal{E}_i)|\le 1\le\ell(\mathcal{E}_i)$ and $w(\mathcal{E}_i)\equiv\ell(\mathcal{E}_i)\pmod{2}$, we obtain $I(\mathcal{E})\equiv\ell(\mathcal{E})\pmod{2}$ and $|I(\mathcal{E})|\le\sum_{i=1}^r\ell(\mathcal{E}_i)\le\ell(\mathcal{E})$.

Setting $\tilde{I}_{p,\delta}(K):=I(\mathcal{E}_{p,\delta}(K))$ on the lifted $\delta$-space of length $m_{p,\delta}(K)$ constructed in Sections~\ref{sec:limit}--\ref{sec:disk-cancel}, Lemma~\ref{lem:diag} gives $\tilde{I}_{p,\delta}(K_1\# K_2)=\tilde{I}_{p,\delta}(K_1)+\tilde{I}_{p,\delta}(K_2)$ and Proposition~\ref{prop:vanish} gives $\tilde{I}_{p,\delta}(K)=0$ whenever $K$ is locally flat slice. Since $J\#(-J)$ is slice for every knot $J$, $\tilde{I}_{p,\delta}(-J)=-\tilde{I}_{p,\delta}(J)$; if $K$ is concordant to $J$ in $\CTOP$, then $K\#(-J)$ is locally flat slice, so $\tilde{I}_{p,\delta}(K)=\tilde{I}_{p,\delta}(J)$. Thus $\tilde{I}_{p,\delta}$ descends to the required homomorphism $I_{p,\delta}\colon\CTOP\to\Z$, proving Theorem~\ref{thm:local-main}.

If $K$ represents a class $\alpha\in\Alg$ of exact order four, any Seifert matrix $V$ of $K$ satisfies the hypotheses of Proposition~\ref{prop:detection}, supplying an admissible pair $(p,\delta)$ for which $m_{p,\delta}(K')\equiv m_{p,\delta}(K)\equiv 1\pmod{2}$ on \emph{every} knot $K'$ representing $\alpha$. Then $I_{p,\delta}(K')$ is an odd integer, hence nonzero, so $nK'$ is not locally flat (or smoothly) slice for any $n\ge 1$. This proves Theorem~\ref{thm:order-four} and Corollary~\ref{cor:nonsplitting} (as a section $s$ to either concordance group would satisfy $4s(\alpha)=s(4\alpha)=0$ on order-four classes $\alpha$, which exist, e.g., by Corollary~\ref{cor:quadratic-case}(a)).

Finally, in Corollary~\ref{cor:genus-bound}, distinct monic irreducibles $f_1,\dots,f_r\in\Q[t]$ remain pairwise coprime and separable over every $\Q_{p_k}$, so $\ord_{\delta_k}\Delta_J=\ord_{f_k}\Delta_J$ for every knot $J$. If $J$ is concordant to $nK$ ($n\ge 1$), then $\ord_{f_k}\Delta_J\ge |I_{p_k,\delta_k}(J)|=n|I_{p_k,\delta_k}(K)|$ by Theorem~\ref{thm:local-main}. Because $f_1,\dots,f_r$ are distinct with $f_k(0)\neq 0$, the degree span of $\Delta_J$ is at least $\sum_{k=1}^r\deg(f_k)\ord_{f_k}\Delta_J$ and at most $2g(J)$. Minimizing over $J\sim nK$ gives $2\gc(nK)\ge n\sum_{k=1}^r\deg(f_k)|I_{p_k,\delta_k}(K)|$; dividing by $n$ and taking limits gives the lower bound. Subadditivity gives $\sgc(K)\le\gc(K)$ and existence of the limit. This proves~\eqref{eq:genus-bound}. Parts~(a) and~(b) are established in Section~\ref{sec:examples}.
\end{proof}

\section{Concordance genus, square-determinant quartics, and unbounded projection cokernels}\label{sec:examples}

For each integer $a\ge 5$, define the reciprocal monic quartic polynomial and $4\times 4$ integral matrix
\[
  f_a(t) \;:=\; t^4 - a t^3 + (2a-1)t^2 - a t + 1,
  \qquad
  V_a \;:=\; \begin{pmatrix}
    1 & 1 & 1 & 0 \\
    1 & 1 & 1 & 1 \\
    0 & 1 & 1 & 1 \\
    -a & 0 & 1 & 1
  \end{pmatrix}.
\]
Setting $x=t+t^{-1}$ gives $t^{-2}f_a(t)=x^2-ax+2a-3$; on $[-2,2]$ this quadratic decreases monotonically from $4a+1$ at $x=-2$ to $1$ at $x=2$, so $f_a$ has no roots on the unit circle $S^1$. Direct expansion gives $\det(V_a-V_a^T)=1$ and $\det(tV_a-V_a^T)=f_a(t)$. By classical realization of unimodular-skew integral matrices~\cite[p.~1471]{Friedl2009}, every $V_a$ is the Seifert matrix of a genus-two knot in $S^3$ (and $\deg f_a=4$ precludes genus less than two).

\begin{proposition}\label{prop:7-7}
The knot $7_7$ has Alexander polynomial $f_5(t)=t^4-5t^3+9t^2-5t+1$, which is $3$-admissible over $\Q_3$, and satisfies $\gc(n\cdot 7_7)=2|n|$ for all $n\in\Z$ and $\sgc(7_7)=2$ in both $\CTOP$ and $\CDIFF$.
\end{proposition}

\begin{proof}
In the Knot Atlas~\cite{KnotAtlas77}, $7_7$ is presented as the closure of the $4$-strand braid $\beta$ with signed Artin generator word $(1,-2,1,-2,3,-2,3)$, whose canonical Bennequin surface has $4$ disks and $7$ bands, hence Euler characteristic $-3$ and genus $2$. Using the unreduced $4\times 4$ Burau representation sending $\sigma_k$ to the block $\left(\begin{smallmatrix}1-t&t\\1&0\end{smallmatrix}\right)$ in rows/columns $(k,k+1)$ and dividing out the invariant vector $(1,1,1,1)^T$ to obtain the $3\times 3$ reduced Burau matrix $C(t)$, direct multiplication and Morton's closed-braid formula~\cite[Sections~1--2, after Theorem~1]{Morton1999} give
\[
  \frac{\det(I_3-C(t))}{1+t+t^2+t^3} \;=\; t^{-3}f_5(t).
\]
Over $\Q_3$, the shifted polynomial $f_5(t-1)=t^4-9t^3+30t^2-42t+21$ satisfies Eisenstein's criterion at $p=3$, so $\delta=f_5$ is irreducible in $\Q_3[t]$ with $f_5(1)=1$, $v_3(f_5(-1))=v_3(21)=1$, and no roots on $S^1$. Thus $(3,f_5)$ satisfies~\eqref{eq:hyp} with $m_{3,f_5}(7_7)=1$, so $|I_{3,f_5}(7_7)|=1$ by Theorem~\ref{thm:local-main}. Corollary~\ref{cor:genus-bound} gives $2\gc(n\cdot 7_7)\ge 4|n|$ and $2\sgc(7_7)\ge 4$, while the $n$-fold connected sum of the genus-two surface of $\pm 7_7$ gives $\gc(n\cdot 7_7)\le 2|n|$.
\end{proof}

\begin{proposition}\label{prop:quartic-family}
For each integer $h\ge 2$, put $a_h=(3^{2h}-1)/4$. Then $f_{a_h}(t)$ is irreducible over $\Q$ with square determinant $f_{a_h}(-1)=3^{2h}$, and factors over $\Q_3$ into two distinct $3$-admissible quadratics $\delta_{h,1},\delta_{h,2}\in\Q_3[t]$ with $v_3(\delta_{h,1}(-1))=2h-1$ and $v_3(\delta_{h,2}(-1))=1$. Every genus-two knot $K_h$ with Alexander polynomial $f_{a_h}$ has exact order four in $\Alg$, and the genus-two family $\{K_h\}_{h\ge 2}$ satisfies Corollary~\ref{cor:genus-bound}\textup{(b)}.
\end{proposition}

\begin{proof}
Set $a=a_h\ge 20$. Substituting $x=-2+y$ into $x^2-ax+2a-3$ yields $y^2-(a+4)y+3^{2h}$, where $a+4=(3^{2h}+15)/4$ has $v_3(a+4)=1$ because $h\ge 2$. Writing $y=3Y$ and dividing by $9$ gives $Y^2-\frac{a+4}{3}Y+3^{2h-2}\equiv Y(Y-u_h)\pmod{3}$ with $u_h\in\F_3^\times$. By Hensel's lemma, the two simple roots lift to $y_1,y_2\in\Z_3$ with $v_3(y_1)=2h-1$ and $v_3(y_2)=1$ (as $y_1 y_2=3^{2h}$). Setting $z_i=y_i-2\in\Z_3$ ($i=1,2$), we have $f_{a_h}(t)=\delta_{h,1}(t)\delta_{h,2}(t)$ over $\Q_3$ with $\delta_{h,i}(t)=t^2-z_i t+1$. Each $\delta_{h,i}$ is monic reciprocal with $\delta_{h,i}(1)=2-z_i=4-y_i\in\Z_3^\times$, $\delta_{h,i}(-1)=2+z_i=y_i$ of odd valuation $2h-1$ or $1$, no roots of unity (since $f_{a_h}$ has no complex unit-circle roots), and discriminant $z_i^2-4=y_i(y_i-4)$ of odd $3$-adic valuation, forcing irreducibility over $\Q_3$.

If $f_{a_h}$ were reducible over $\Q$, any nonconstant proper monic factor in $\Q[t]$ would have no roots on $S^1$ or at $\pm 1$ and by unique factorization in $\Q_3[t]$ would have to coincide with $\delta_{h,1}$ or $\delta_{h,2}$, forcing $z_i\in\Q$. However, the rational trace discriminant $(a-4)^2-4$ satisfies $(a-5)^2 < (a-4)^2-4 < (a-4)^2$ since $a\ge 20$, so it is not a rational square. Hence $f_{a_h}$ is irreducible over $\Q$.

Take any genus-two realization, with $4\times4$ Seifert matrix $V$. The degree span four and $\det(V-V^T)=1=f_{a_h}(1)$ force $\det(tV-V^T)=f_{a_h}$, so $\det V=1$. Use the isometry of Proposition~\ref{prop:detection}. Over $\Q_3$ the two distinct reciprocal primary planes are orthogonal and nonsingular. The symmetric form $Q_1$ on the first has odd determinant valuation by Lemma~\ref{lem:local-hasse}(b). A metabolizer of two copies of $V$ would give an invariant Lagrangian over $\Q_3$, split by the primary projectors and hence Lagrangian on each doubled plane. But if $Q_1^{\oplus 2}$ were hyperbolic, comparison with $Q_1\oplus(-Q_1)$ and Witt cancellation would give $Q_1\cong -Q_1$, contrary to Lemma~\ref{lem:local-hasse}(a).

To prove that four copies are metabolic, take $K=\Q[t]/(f_{a_h})$ with fixed field $k$ for inversion of $t$. The rank-one Hermitian form $H$ from Step~2 of Proposition~\ref{prop:detection} gives a binary form $Q_H(x)=H(x,x)$ over $k$. At any finite place $v$ of $k$, $(Q_H)_v^{\oplus 2}$ has dimension four and square determinant, so~\eqref{eq:hasse-sign} and local classification give an isometry with its negative, also at dyadic places. Thus $(Q_H)_v^{\oplus 4}$ is hyperbolic. At real places the quadratic algebra splits, since otherwise conjugation would send the image of $t$ to its inverse, giving a root on the unit circle. The norm plane is therefore hyperbolic there, and the complex case is automatic. Hasse--Minkowski over $k$ gives hyperbolicity of $Q_H^{\oplus 4}$. The last induction in Lemma~\ref{lem:hermitian-hasse} makes $H^{\oplus 4}$ metabolic. Taking the trace, recovering the Seifert form and intersecting with the integral lattice prove the assertion.

Choosing $\varepsilon_h\in\{\pm 1\}$ so that $\varepsilon_h I_{3,\delta_{h,1}}(K_h)=+1$, pairwise distinctness of the rational irreducibles $f_{a_h}$ gives $\varepsilon_h I_{3,\delta_{h,1}}(K_{h'})=\delta_{h,h'}$, defining a homomorphism $\CTOP\to\bigoplus_{h\ge 2}\Z$ (finite support per knot since only finitely many $f_{a_h}$ divide $\Delta_K$) that splits the inclusion of $\bigoplus_{h\ge 2}\Z\langle[K_h]\rangle$. Composition with the forgetful map gives the smooth splitting as well. Applying~\eqref{eq:genus-bound} alongside the genus-two connected-sum upper bound proves
\[
  \gc\Big(\sum_h b_h K_h\Big) \;=\; \sgc\Big(\sum_h b_h K_h\Big) \;=\; 2\sum_h |b_h|,
\]
and one may adjoin $7_7$ as an additional basis element with the same formula.
\end{proof}

We conclude this section by proving Proposition~\ref{prop:intro-nonsurj}, demonstrating why surjectivity of $q_j\colon H_j\to D_j$ fails and why the losses $e$ and $b$ in Section~\ref{sec:limit} are unbounded even at genus three.

\begin{proposition}\label{prop:unbounded-cokernel}
For each integer $s\ge 1$, set $a=2+2\cdot 3^{2s}$, $\Phi_6(t)=t^2-t+1$, and $g_s(t)=f_a(t)\Phi_6(t)$. Let
\[
  V_{(s)} \;:=\; \begin{pmatrix}
    1 & 1 & 1 & 1 & 0 & -a-1 \\
    1 & 1 & 1 & 1 & 1 & 0 \\
    1 & 1 & 1 & 1 & 1 & 1 \\
    0 & 1 & 1 & 1 & 1 & 1 \\
    -a-1 & 0 & 1 & 1 & 1 & 1 \\
    -a^2-2 & -a-1 & 0 & 1 & 1 & 1
  \end{pmatrix}.
\]
Then $\det V_{(s)}=1$, $\det(V_{(s)}-V_{(s)}^T)=1$, and $tV_{(s)}-V_{(s)}^T$ presents the cyclic module $\Z[t^{\pm 1}]/(g_s(t))$, realized by a genus-three knot $J_s\subset S^3$. Over $\Q_3$, $f_a(t)=\delta_1(t)\delta_2(t)$ splits into two $3$-admissible quadratics. For either $\delta_i$ and every level $j\ge 1$ \textup{(}$n_j=2\cdot 3^j$\textup{)}, the torsion projection $q_j\colon H_j\to D_j$ has $\coker(q_j)\cong(\Z/3^s)^2$ of index $3^{2s}$ \textup{(}$e=s$\textup{)}, whereas the least denominator exponent in Lemma~\ref{lem:projector} is $b=2s$. On the ribbon double $J_s\#(-J_s)$, $q_j$ has cokernel of index $3^{4s}$.
\end{proposition}

\begin{proof}
Let $T\in M_6(\Z)$ be the companion matrix of the monic sextic $g_s(t)=t^6+\sum_{k=0}^5 c_k t^k$ acting on columns ($Te_k=e_{k+1}$ for $0\le k\le 4$, $Te_5=-\sum_{k=0}^5 c_k e_k$). Direct matrix multiplication verifies $\det V_{(s)}=1$, $\det(V_{(s)}-V_{(s)}^T)=1$, and $V_{(s)}T=V_{(s)}^T$. Hence $tV_{(s)}-V_{(s)}^T=V_{(s)}(tI_6-T)$, where $V_{(s)}\in\mathrm{SL}_6(\Z)$ and $\coker_{\Z[t^{\pm 1}]}(tI_6-T)\cong\Z[t^{\pm 1}]/(g_s(t))$ via $e_k\mapsto t^k$ (and similarly for $V_{(s)}^T-tV_{(s)}$ since $\det T=g_s(0)=1$). Realization~\cite[p.~1471]{Friedl2009} yields a genus-three knot $J_s$ with Seifert matrix $V_{(s)}$.

Substituting $x=1+3^s Y$ into $x^2-ax+2a-3$ and dividing by $3^{2s}$ gives $Y^2-2\cdot 3^s Y+2\equiv Y^2-1\pmod{3}$, whose simple roots $\pm 1\in\F_3$ lift by Hensel's lemma to roots $z_i=1+3^s Y_i\in\Z_3$ ($i=1,2$) with $v_3(z_i-1)=v_3(z_1-z_2)=s$. For $s=1$ we have $a=20=a_2$, recovering $\{v_3(z_1+2),v_3(z_2+2)\}=\{1,3\}$ from Proposition~\ref{prop:quartic-family}; for $s>1$, $z_i+2=3+3^s Y_i$ gives $v_3(z_i+2)=1$ for both $i$. Thus $\delta_i(t)=t^2-z_i t+1$ ($i=1,2$) are irreducible over $\Q_3$ and satisfy~\eqref{eq:hyp}.

Now set $A=\Z_3[t]/(g_s)$ and $D=\Z_3[t]/(\delta_i)$. Because $\Phi_6(t)\mid t^6-1\mid t^{2\cdot 3^j}-1$ for every $j\ge 1$ while the roots of $f_a$ are not roots of unity, the rational image $R_j(A\otimes_{\Z_3}\Q_3)$ equals $\Phi_6(t)\Q_3[t]/(g_s)$ already for $j=1$ ($j_0=1$ in Proposition~\ref{prop:cokernel}). Since $A/\Phi_6(t)A\cong\Z_3[t]/(\Phi_6)$ is free of rank $2$ over $\Z_3$, we have $A\cap W=\Phi_6(t)A$, whose projection to $D=\Z_3[t]/(t^2-z_i t+1)$ is generated by $\Phi_6(t)\equiv(z_i-1)t\pmod{\delta_i}$. Because $t$ is a unit in $D$ and $v_3(z_i-1)=s$, we obtain $P(A\cap W)=3^s D$ and $\coker(q_j)\cong D/3^s D\cong(\Z/3^s)^2$ of order $3^{2s}$ ($e=s$) for all $j\ge 1$. On $J_s\#(-J_s)$, $A$, $D$, and $q_j$ split as direct sums of two copies, squaring the cokernel index to $3^{4s}$. Finally, any polynomial $f\in\Z_3[t]$ annihilating $\Phi_6$ and $\delta_{3-i}$ is divisible over $\Z_3[t]$ by the monic polynomial $\Phi_6\delta_{3-i}$, which acts on $D$ as $(z_i-1)(z_i-z_{3-i})t^2$, an element of $\Z_3^\times\cdot 3^{2s}$ times an invertible operator on $D$; multiplying $\Phi_6\delta_{3-i}$ by a polynomial representative of the inverse unit in $D$ shows that the minimal projector denominator exponent is $b=2s>s=e$.
\end{proof}

\section{Lifted linking forms on double covers and rational homology cobordism}\label{sec:finite-witt}

In this final section we construct the Witt group $\WittLift$ of lifted linking forms and establish Theorems~\ref{thm:det-hom} and~\ref{thm:three-manifold} and Corollary~\ref{cor:det-indep}. All proofs here operate directly on finite abelian groups of odd order and use only classical prime-power Casson--Gordon invariants (or Heegaard Floer correction terms), independently of Sections~\ref{sec:arith}--\ref{sec:examples}.

Throughout this section, every underlying group $A$ of a form is a finite abelian group of \emph{odd} order. A \emph{linking form} on $A$ is a symmetric bilinear pairing $b\colon A\times A\to\QZ$ such that $b(x,\cdot)=0$ implies $x=0$. For subgroups $U,U'\le A$, its orthogonal complement $U^\perp=\{x\in A : b(x,u)=0\ \forall u\in U\}$ satisfies $|U|\,|U^\perp|=|A|$, $U^{\perp\perp}=U$, and $(U\cap U')^\perp=U^\perp+U'^\perp$.

\begin{definition}\label{def:lifted-form}
A \emph{lifted linking form} is a triple $T=(A,b,h)$ consisting of a finite abelian group $A$ of odd order, a linking form $b$ on $A$, and a function $h\colon A\to\Q$ (not required to be quadratic or even) satisfying $h(0)=0$ and
\[
  h(x) \;\equiv\; b(x,x) \pmod{\Z}
  \qquad\text{for all }x\in A.
\]
Define $T\oplus T'=(A\oplus A',b\oplus b',(x,x')\mapsto h(x)+h'(x'))$ and $-T=(A,-b,-h)$. An isomorphism $(A,b,h)\to(A',b',h')$ is a group isomorphism $\phi\colon A\xrightarrow{\sim}A'$ with $b'(\phi(x),\phi(y))=b(x,y)$ and $h'(\phi(x))=h(x)$ for all $x,y\in A$. A \emph{metabolizer} of $T$ is a subgroup $M\subseteq A$ such that $M=M^\perp$ and $h(x)=0$ for all $x\in M$; if one exists, $T$ is called \emph{metabolic}.
\end{definition}

\begin{lemma}\label{lem:witt-group}
Writing $T\sim T'$ whenever $T\oplus(-T')$ is metabolic defines an equivalence relation on isomorphism classes of lifted linking forms. Under $\oplus$, the equivalence classes form an abelian group $\WittLift$ with $-[T]=[-T]$, and $[T]=0$ in $\WittLift$ if and only if $T$ is metabolic.
\end{lemma}

\begin{proof}
The diagonal $\{(x,x):x\in A\}$ is a metabolizer of $T\oplus(-T)$. Suppose $T\oplus S$ and $S$ are metabolic with metabolizers $M\subseteq A\oplus A_S$ and $N\subseteq A_S$. Put $D=0\oplus N\subseteq D^\perp=A\oplus N$ and $M'=(M\cap D^\perp)+D$. By the modular law, $(M')^\perp=(M+D)\cap D^\perp=(M\cap D^\perp)+D=M'$, so the image $M_0=\{x\in A : (x,n)\in M\text{ for some }n\in N\}$ of $M'$ in $D^\perp/D=A$ satisfies $M_0^\perp=M_0$. For $(x,n)\in M$ with $n\in N$, $h_T(x)=h_T(x)+h_S(n)=0$, so $M_0$ is a metabolizer of $T$. Applying this to $(T\oplus(-T''))\oplus((-T')\oplus T')$ gives transitivity, and the group axioms follow.
\end{proof}
Write $\Delta_v h(x)=h(x+v)-h(x)$ for the forward difference on $A$.
\begin{lemma}\label{lem:finite-periods}
Let $(A,b,h)$ be a lifted linking form and $v\in A$. If $\Delta_v^k h=0$ on $A$ for some $k\ge 1$, then $v=0$.
\end{lemma}

\begin{proof}
For each fixed $x\in A$, the function $n\mapsto h(x+nv)$ from $\Z$ to $\Q$ has vanishing $k$-th forward difference, so it is a rational polynomial. Because $A$ is finite, this polynomial is periodic and hence constant. Thus $h(x+v)=h(x)$ for all $x\in A$; reducing modulo $\Z$ gives $2b(x,v)+b(v,v)=0$ in $\QZ$. Setting $x=0$ yields $b(v,v)=0$, so $b(2x,v)=0$ for all $x\in A$. Since $|A|$ is odd, multiplication by $2$ is onto $A$ and nonsingularity gives $v=0$.
\end{proof}

\begin{definition}\label{def:finite-irred}
A lifted linking form $T=(A,b,h)$ with $A\neq 0$ is \emph{irreducible} if:
\begin{enumerate}
  \item[\textup{(i)}] the only subgroup $U\subseteq U^\perp$ satisfying $h(x+u)=h(x)$ for all $x\in U^\perp$ and $u\in U$ is $U=0$; and
  \item[\textup{(ii)}] $T$ is not isomorphic to $T'\oplus T''$ with both underlying groups nonzero.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:finite-reduce}
Every lifted linking form on $A$ is equivalent in $\WittLift$ to a \textup{(}possibly empty\textup{)} orthogonal sum of irreducible lifted linking forms whose group orders multiply to $|A|$ divided by an integer square.
\end{lemma}

\begin{proof}
If a nonzero subgroup $U\subseteq U^\perp$ violates~(i), then $b$ and $h$ descend to a lifted linking form $T_U$ on $U^\perp/U$ of order $|A|/|U|^2$, and $\{(x,x+U):x\in U^\perp\}\subseteq A\oplus(U^\perp/U)$ is an isotropic subgroup of order $|U^\perp|=(|A|\cdot|U^\perp/U|)^{1/2}$ on which $h-h_U$ vanishes, so $T\sim T_U$. If $T$ violates~(ii), decompose it orthogonally. Finiteness of $|A|$ ensures termination.
\end{proof}

\begin{theorem}\label{thm:finite-cancel}
Let $T_1,\dots,T_n$ \textup{(}$T_i=(A_i,b_i,h_i)$\textup{)} be irreducible lifted linking forms and let $M$ be a metabolizer of $T_1\oplus\dots\oplus T_n$. Then there exist a fixed-point-free involution $i\mapsto i^*$ of $\{1,\dots,n\}$ and isomorphisms $\phi_i\colon T_i\xrightarrow{\sim}-T_{i^*}$ with $\phi_{i^*}=\phi_i^{-1}$ such that $M$ is the direct sum of the graphs $\{x+\phi_i(x):x\in A_i\}\subseteq A_i\oplus A_{i^*}$, one graph for each unordered pair $\{i,i^*\}$.
\end{theorem}

\begin{proof}
Write $\pi_i$ for projection of $A=\bigoplus_{i=1}^n A_i$ to $A_i$, and put $H=\sum_{i=1}^n h_i\circ\pi_i$.

\emph{Step 1.} For $U=M\cap A_i$, $M=M^\perp$ gives $U=\pi_i(M)^\perp$ in $A_i$, so $\pi_i(M)=U^\perp\supseteq U$. Choosing $m\in M$ with $\pi_i(m)=x\in U^\perp$, we have $m,m+u\in M$ for all $u\in U$, so $h_i(x+u)-h_i(x)=H(m+u)-H(m)=0$. By Definition~\ref{def:finite-irred}(i), $M\cap A_i=0$ and $\pi_i(M)=A_i$ (excluding $n=1$ since $A_1\neq 0$).

\emph{Step 2.} For $i\neq j$, set $W_{ij}:=\pi_i(M\cap\ker\pi_j)\subseteq A_i$. Every $u\in W_{ij}^\perp\subseteq A_i$ lies in $(M\cap\ker\pi_j)^\perp=M+A_j$, so $u+t\in M$ for some $t\in A_j$. Given $w\in W_{ij}$ (lifted to $m\in M\cap\ker\pi_j$ with $\pi_i(m)=w$) and $x\in A_i$ (lifted to $y\in M$ with $\pi_i(y)=x$), all four arguments of $(\Delta_m\Delta_{u+t}H)(y)$ belong to $M$, so $(\Delta_w\Delta_u h_i)(x)=0$ for all $x\in A_i$, $w\in W_{ij}$, and $u\in W_{ij}^\perp$. Any $v\in W_{ij}\cap W_{ij}^\perp$ satisfies $\Delta_v^2 h_i=0$, hence $v=0$ by Lemma~\ref{lem:finite-periods}. Thus $A_i=W_{ij}\oplus W_{ij}^\perp$, and evaluating at $x=0$ gives $h_i(w+u)=h_i(w)+h_i(u)$, splitting $T_i$ orthogonally; by Definition~\ref{def:finite-irred}(ii), $W_{ij}=0$ or $W_{ij}=A_i$.

\emph{Step 3.} If $W_{ij}=A_i$ for every $j\neq i$, then for any $v\in A_i$ we may pick $m_j\in M\cap\ker\pi_j$ with $\pi_i(m_j)=v$ for each $j\neq i$; applying $\prod_{j\neq i}\Delta_{m_j}$ to $H$ on $M$ yields $\Delta_v^{n-1}h_i=0$ on $\pi_i(M)=A_i$, forcing $v=0$ by Lemma~\ref{lem:finite-periods} and contradicting $A_i\neq 0$. Thus for each $i$ some $j\neq i$ has $W_{ij}=0$.

\emph{Step 4.} When $W_{ij}=0$, we have $W_{ij}^\perp=A_i$, so every $u\in A_i$ admits a unique $t=\phi_i(u)\in A_j$ with $u+\phi_i(u)\in M$ (uniqueness and injectivity follow from $M\cap A_j=M\cap A_i=0$). For any $w=\pi_j(m)\in W_{ji}$ ($m\in M\cap\ker\pi_i$), isotropy of $M$ gives $0=b(m,u+\phi_i(u))=b_j(w,\phi_i(u))$ for all $u\in A_i$, so $W_{ji}\perp\phi_i(A_i)\neq 0$, forcing $W_{ji}\neq A_j$ and hence $W_{ji}=0$ by Step~2. By symmetry $\phi_i\colon A_i\xrightarrow{\sim}A_j$ is a group isomorphism, and isotropy and vanishing of $H$ on $M$ make $\phi_i\colon T_i\xrightarrow{\sim}-T_j$ an isomorphism of lifted forms. No other $j'\neq i,j$ can satisfy $W_{ij'}=0$, else $0=b(u+\phi_i(u),u'+\phi'_i(u'))=b_i(u,u')$ for all $u,u'\in A_i$. Setting $i^*=j$ gives $(i^*)^*=i$, and the direct sum of the resulting graphs lies in $M$ and has order $|A|^{1/2}=|M|$.
\end{proof}

\begin{corollary}\label{cor:witt-structure}
The group $\WittLift$ is presented as an abelian group by the isomorphism classes $[S]$ of irreducible lifted linking forms subject only to the relations $[S]+[-S]=0$. Consequently,
\[
  \WittLift \;\cong\; \bigoplus_{\{S,-S\},\,S\not\cong -S}\Z \;\oplus\; \bigoplus_{S\cong -S}\Z/2\Z,
\]
both indexing sets are countably infinite, and every element of finite order in $\WittLift$ has order at most two.
\end{corollary}

\begin{proof}
The presentation group $F_{\WittLift}$ surjects onto $\WittLift$ by Lemma~\ref{lem:finite-reduce}, every class in $F_{\WittLift}$ is a positive sum of generators via $-[S]=[-S]$, and if $\sum_i[S_i]\mapsto 0$ in $\WittLift$, then $\bigoplus_i S_i$ is metabolic and cancels pairwise in $F_{\WittLift}$ by Theorem~\ref{thm:finite-cancel}.

There are only countably many finite groups, rational-valued functions on their underlying sets and pairings up to isomorphism. For $m\ge0$ integral, take $A=\Z/3$, $b(x,y)=xy/3$, $h(\pm1)=m+1/3$ and $h(0)=0$. Each is irreducible by prime order and cannot be self-negative since $-1$ is nonsquare modulo $3$. For $A=\Z/5$, $b(x,y)=xy/5$, put $h(\pm 1)=m+1/5$, $h(\pm2)=-(m+1/5)$ and $h(0)=0$. These are irreducible and self-negative via multiplication by $2$. In each family $\max |h|$ distinguishes the orbits.
\end{proof}

For any linking form $(A,b)$ of odd order, define its normalized Gauss sum
\[
  \gamma(A,b) \;:=\; |A|^{-1/2}\sum_{x\in A} e^{2\pi i\,b(x,x)}.
\]

\begin{lemma}\label{lem:gauss}
\textup{(a)} $\gamma$ is multiplicative under orthogonal sums and $\gamma(A,-b)=\overline{\gamma(A,b)}$.
\textup{(b)} If $U\subseteq U^\perp$, then $\gamma(A,b)=\gamma(U^\perp/U,\bar{b})$; in particular $\gamma(A,b)=1$ whenever $A$ admits $U=U^\perp$.
\textup{(c)} One has $\gamma(A,b)\in\{\pm 1\}$ if $|A|\equiv 1\pmod{4}$ and $\gamma(A,b)\in\{\pm i\}$ if $|A|\equiv 3\pmod{4}$.
\end{lemma}

\begin{proof}
Assertion~(a) is immediate. For~(b), summing over cosets $x+U$ gives
\[
  \sum_{u\in U}e^{2\pi i b(x+u,x+u)} \;=\; e^{2\pi i b(x,x)}\sum_{u\in U}e^{2\pi i b(2x,u)},
\]
which equals $|U|\,e^{2\pi i b(x,x)}$ if $x\in U^\perp$ (since $|A|$ is odd) and $0$ otherwise; dividing by $|A|^{1/2}=|U|\,|U^\perp/U|^{1/2}$ proves~(b). For~(c), separate the orthogonal primary groups. On each nonzero $p$-group of exponent $p^e$, nonsingularity gives a pairing value of order $p^e$. Polarization and oddness give a self-pairing of that order, splitting off its nonsingular cyclic subgroup. Proceed inductively (compare~\cite[discussion of odd primes]{Wall1963}). On a cyclic group of order $p^e$ with $e\ge2$, its subgroup of order $p$ is isotropic, so~(b) reduces $e$ by two. For $e=1$ the sum $G=\sum_{x\bmod p}e^{2\pi i u x^2/p}$ with $p\nmid u$ has $|G|^2=p$ by the invertible substitution $(x,y)\mapsto(x-y,x+y)$. Separating squares and nonsquares gives $\bar G=(\frac{-1}{p})G$, proving~(c) by multiplication.
\end{proof}

\begin{proposition}\label{prop:gauss-lift}
There exist unique homomorphisms $\varphi\colon\WittLift\to\Z$ and $\delta_2\colon\WittLift\to\Z/2\Z$ such that on irreducible generators $S$, $(\varphi(S),\delta_2(S))$ takes values $(1,0)$, $(-1,0)$, $(0,0)$, $(0,1)$ according as $\gamma(S)=i,-i,1,-1$, and for every lifted linking form $T=(A,b,h)$,
\[
  \gamma(A,b) \;=\; i^{\varphi(T)}(-1)^{\delta_2(T)}.
\]
In particular, $\varphi(T)$ is odd if and only if $|A|\equiv 3\pmod{4}$, in which case $[T]$ has infinite order in $\WittLift$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gauss}(a), $\varphi(-S)=-\varphi(S)$ and $\delta_2(-S)=\delta_2(S)$, so both extend to $\WittLift$ by Corollary~\ref{cor:witt-structure}. Because $\gamma$ descends to a homomorphism $\WittLift\to\{\pm 1,\pm i\}$ by Lemma~\ref{lem:gauss}(a)--(b) and agrees with $i^\varphi(-1)^{\delta_2}$ on irreducible generators, equality holds on all of $\WittLift$; Lemma~\ref{lem:gauss}(c) gives the parity statement.
\end{proof}
The factor $(-1)^{\delta_2}$ is necessary. On $\Z/5$ take $b(x,y)=2xy/5$, $h(\pm1)=2/5$, $h(\pm2)=-2/5$, $h(0)=0$. Multiplication by $2$ identifies the triple with its negative. Its Gauss sum is $-1$ by direct evaluation, whereas every integer-valued homomorphism kills this class.

To prove Theorem~\ref{thm:det-hom}, let $\lambda_K$ be the torsion linking form on $H_1(\Sigma_K;\Z)$ and $\sigma(K,\chi)\in\Q$ the prime-power Casson--Gordon signature (denoted $\sigma_1\tau(K,\chi)$ in~\cite{CG1986}). Here the finite character is extended over surgery by killing the free meridian, and the signature is averaged at $1$. Compare the earlier use of linking pairings with character data in~\cite[Section~2]{Gilmer1983} and the correction-term obstruction in~\cite[Proposition~2.7]{GollaLarson2021}.

\begin{theorem}[Casson--Gordon and additivity]\label{thm:CG-summary}
\textup{(a)} If $K$ is topologically locally flat slice, there exists a subgroup $L=L^\perp\subseteq H_1(\Sigma_K;\Z)$ such that $\sigma(K,\chi)=0$ for every character $\chi\colon H_1(\Sigma_K;\Z)\to\QZ$ of prime-power order vanishing on $L$.
\textup{(b)} For characters whose orders are powers of the same prime, allowing the zero character, under the induced identifications one has $\sigma(K\# K',\chi\oplus\chi')=\sigma(K,\chi)+\sigma(K',\chi')$, $\sigma(-K,\chi)=-\sigma(K,\chi)$, and $\sigma(K,0)=0$.
\end{theorem}

For (a) apply~\cite[Theorem~2, pp.~192--193]{CG1986} with cover degree two and use the locally flat version as in~\cite[discussion preceding Theorem~16 and Theorem~16]{GL2013}. The character metabolizer in the latter formulation corresponds by the linking duality to $L$. Its annihilator is exactly $L$ since $L=L^\perp$. For (b) see~\cite[Section~2, Theorems~2.1 and~2.3--2.5]{LN2011}, including additivity and triviality at the zero character. Reversing orientation negates the intersection forms. Inverting the meridian variable interchanges the two one-sided limits and preserves their mean. Complex conjugation together with this inversion gives invariance of the average under $\chi\mapsto-\chi$.
\begin{lemma}\label{lem:double-mod}
There is a universal sign $\varepsilon\in\{\pm 1\}$, depending only on orientation conventions, such that for every knot $K$ and every element $x\in H_1(\Sigma_K;\Z)$ of prime-power order \textup{(}including $x=0$\textup{)},
\[
  \sigma\big(K,\lambda_K(x,\cdot)\big) \;\equiv\; 2\varepsilon\,\lambda_K(x,x) \pmod{\Z}.
\]
\end{lemma}

\begin{proof}
The case $x=0$ follows from Theorem~\ref{thm:CG-summary}. Otherwise let $q>1$ be the odd order of $x$ and set $\chi=\lambda_K(x,\cdot)$, with values in $C_q=\frac1q\Z/\Z$. We give the calibration for the averaged signature directly, retaining its ordinary signature subtraction.

For any closed oriented three-manifold with maps $(N,\chi,\eta)$ to $B(C_q\times\Z)$, bound $r$ copies by a smooth oriented $W$ with extending maps. Indeed, low-degree oriented bordism agrees with integral homology in degree three by the vanishing of the coefficient groups in dimensions one to three. Since $H_2(BC_q;\Z)=0$, projection off the integral coordinate gives
\[
  \Omega^{\mathrm{SO}}_3(B(C_q\times\Z))\ \cong\
  \Omega^{\mathrm{SO}}_3(BC_q)\ \cong\ \Z/q.
\]
For the twist $\exp(2\pi i\chi)t^\eta$ over $\C(t)$, let $s$ be the mean of the two signature limits at $1$, less the ordinary signature, all divided by $r$~\cite[pp.~190--195]{CG1986}. One may compute the limits by generic unitary specialization. In finite chain and duality matrices, the ranks and the chosen bases of cycles modulo boundaries specialize away from finitely many zeros of minors or denominators. Thus the specialized nonsingular quotient computes the same signature there. Gluing two fillings after repeating to common multiplicity proves independence by Novikov additivity across the closed boundary and equality of twisted and ordinary signatures on a closed manifold~\cite[Theorem~8.6(2)]{FNOP2024}. Both limits have the parity of the generic rank, so their mean is integral. Thus $s\bmod\Z$ vanishes on a single boundary and gives a homomorphism on the displayed bordism group. Its value modulo $\Z$ is unchanged by setting $\eta=0$.

For $\sigma(K,\chi)$ the manifold $N$ is zero surgery on the lift of $K$ in $\Sigma_K$, and $\eta$ sends the free meridian to one. The lifted branch knot bounds a lift of a Seifert surface. After forgetting $\eta$, the surgery trace therefore extends $\chi$ and identifies the class with $(\Sigma_K,\chi)$. With $\beta$ the integral Bockstein, the characteristic number $\langle\chi\smile\beta\chi,[N]\rangle$ also descends to bordism over $BC_q$. On $\Sigma_K$ it equals $\lambda_K(x,x)$ up to a fixed sign, since $\PD\beta\chi$ represents the linking dual of $\chi$ up to that sign. This follows by lifting the character cochain rationally and evaluating its coboundary on a chain bounding a multiple of a torsion cycle.

On the boundary of the $+q$ surgery trace on the unknot, send the meridian $\mu$ to $1/q$. The inverse surgery matrix gives $\lambda(\mu,\mu)=s_0/q$ with fixed $s_0=\pm1$, so $x=s_0\mu$ and $\lambda(x,x)=s_0/q$. This characteristic number has order $q$, proving generation. Take $\eta=0$ so the form is constant in $t$. With matrix $(q)$, empty Seifert matrix and character index one, \cite[Lemma~3.1]{CG1978} gives $1-2(q-1)/q$ for ordinary minus twisted signature after normalization. Our order of subtraction gives $1-2/q\equiv-2/q$, so $\varepsilon=-s_0$ works uniformly. We keep the factor two in this convention when comparing with~\cite[Theorem~2.6]{LN2011}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det-hom} and Corollary~\ref{cor:det-indep}]
For any odd prime $p$, let $H_p(K)=H_1(\Sigma_K;\Z)_p$ of order $p^{v_p(\det K)}$. Because every $x\in H_p(K)$ has $p$-power order and $\gcd(2,|H_p(K)|)=1$, Lemma~\ref{lem:double-mod} ensures that $T_p(K):=\big(H_p(K),\,2\varepsilon\lambda_K,\,x\mapsto\sigma(K,\lambda_K(x,\cdot))\big)$ is a lifted linking form. By Theorem~\ref{thm:CG-summary}, $T_p(K\# K')\cong T_p(K)\oplus T_p(K')$, $T_p(-K)\cong -T_p(K)$ (use $x\mapsto-x$ to offset reversal of the linking pairing in the character), and if $K$ is locally flat slice then $M=L\cap H_p(K)$ satisfies $M^\perp=M$ in $H_p(K)$ and $\sigma(K,\lambda_K(x,\cdot))=0$ for all $x\in M$, so $[T_p(K)]=0\in\WittLift$. Thus $K\mapsto[T_p(K)]$ induces a homomorphism $\CTOP\to\WittLift$. For $p\equiv 3\pmod{4}$, $|H_p(K)|=p^{v_p(\det K)}\equiv 3\pmod{4}$ if and only if $v_p(\det K)$ is odd, so $\varphi_p:=\varphi\circ T_p\colon\CTOP\to\Z$ satisfies Theorem~\ref{thm:det-hom} by Proposition~\ref{prop:gauss-lift}. In Corollary~\ref{cor:det-indep}, the integer matrix $(\varphi_{p_m}(K_i))$ has odd, hence nonzero, determinant.
\end{proof}

\begin{corollary}[Tower-free double-cover proof of Conjecture~\ref{conj:ln-weak} and the quadratic case of Conjecture~\ref{conj:ln-strong}]\label{cor:quadratic-case}
\textup{(a)} Every knot in the algebraic concordance class of the $5$-twisted double matrix $V^{(5)}=\left(\begin{smallmatrix}5&1\\0&-1\end{smallmatrix}\right)$ \textup{(}which has exact order four in $\Alg$ and $|\det(V^{(5)}+(V^{(5)})^T)|=21$\textup{)} has $v_3(\det K)$ odd and hence infinite order in $\CTOP$.
\textup{(b)} Every knot $K$ of exact order four in $\Alg$ whose normalized Alexander polynomial has degree two \textup{(}in particular, every knot of genus one and exact algebraic order four\textup{)} has infinite order in $\CTOP$.
\end{corollary}

\begin{proof}
For~(a), if $A$ is metabolic then in an adapted basis $A+A^T=\left(\begin{smallmatrix}0&D_1\\D_1^T&E_1\end{smallmatrix}\right)$ has $|\det(A+A^T)|=(\det D_1)^2$, so $\det K=|\det(V+V^T)|$ modulo rational squares depends only on $[K]\in\Alg$; for $V^{(5)}$ it is $21$, forcing $v_3(\det K)$ odd throughout the class. Direct verification confirms that $[V^{(5)}]\in\Alg$ has exact order four: on $r$ copies, $(x,y)\in\Q^r\oplus\Q^r$ is isotropic for $V^{(5)}+(V^{(5)})^T$ if and only if $|2y-x|^2=21|x|^2$, which has only the zero solution for $r\le 2$ by $3$-adic valuation, whereas for $r=4$ setting $C=\left(\begin{smallmatrix}1&2\\-2&1\end{smallmatrix}\right)$ and $B=\left(\begin{smallmatrix}0&C\\C^T&I_2\end{smallmatrix}\right)$ gives $B^T=B$ and $B^2=B+5I_4$, so $\{(z,Bz):z\in\Z^4\}\subset\Z^8$ is an integral metabolizer of $(V^{(5)})^{\oplus 4}$ since $5I_4+B-B^T B=0$.

For~(b), by Levine's quadratic criterion~\cite[Corollary~23]{Levine1969b} (see~\cite[Theorem~4.3]{LN2001}), a knot with quadratic Alexander polynomial $\Delta$ has exact order four in $\Alg$ if and only if $\Delta(1)\Delta(-1)=-p^a q_0$ for some prime $p\equiv 3\pmod{4}$, $a>0$ odd, and $q_0>0$ coprime to $p$; as $|\Delta(1)|=1$ and $|\Delta(-1)|=\det K$, Theorem~\ref{thm:det-hom} applies. Here $\Delta$ has powers from $0$ to $2$. In the reducible case the roots are reciprocal rational numbers and the determinant is a square by reciprocal factorization and $|\Delta(1)|=1$. A genus-one knot has $\deg\Delta=2$ or $\Delta=1$ (algebraically slice).
\end{proof}

\begin{example}\label{ex:ln-rank4}
Livingston and Naik~\cite[Section~4, p.~167]{LN2001} singled out a genus-one knot with Seifert matrix $\left(\begin{smallmatrix}21&53\\52&21\end{smallmatrix}\right)$, $\Delta_K(t)\doteq 2315t^2-4631t+2315$, $\det K=9261=3^3\cdot 7^3$, and $H_1(\Sigma_K;\Z)\cong\Z/3\oplus\Z/9\oplus\Z/7\oplus\Z/49$ as the coefficient-minimal quadratic example of algebraic order four outside their cyclic theorem. Indeed the entries of $V+V^T$ have gcd $21$ and the Smith factors are $21,441$, giving two generators. The earlier paper already reports exclusion of order four, also covered by~\cite[Theorem~1.2]{LN2011}. Both Theorem~\ref{thm:local-main} and Theorem~\ref{thm:det-hom} show immediately that $K$ has infinite order in $\CTOP$.
\end{example}

\begin{remark}[Necessity of $p\equiv 3\pmod{4}$]\label{rem:p-mod-4}
Theorems~\ref{thm:local-main} and~\ref{thm:det-hom} fail for $p\equiv 1\pmod{4}$: the figure-eight knot $4_1$ has $\Delta_{4_1}(t)\doteq t^2-3t+1$, $\det 4_1=5$, and concordance order two by negative amphichirality and the nonsquare determinant. The displayed polynomial shifted by $t\mapsto t-1$ is Eisenstein at $5$ and its roots are real off the unit circle. Algebraically, on $A=\Z/5\Z$ with $b(x,y)=xy/5\bmod\Z$ and $h(0)=0$, $h(\pm 1)=\frac{1}{5}$, $h(\pm 2)=-\frac{1}{5}$, multiplication by $2$ is an isomorphism $T\xrightarrow{\sim}-T$, so $[T]\in\WittLift$ has order two since its underlying group has nonsquare order.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:three-manifold}]
Let $Y$ be as in the statement, with odd-order $A=H_1(Y;\Z)$. Use its unique spin structure $\mathfrak t_0$ as origin for $\Spin^c(Y)$ and set $\mathfrak t_x=\mathfrak t_0+\PD(x)$. Put $d_Y^0(x)=d(Y,\mathfrak t_x)-d(Y,\mathfrak t_0)$. In the convention where boundary linking is the negative inverse intersection pairing, $d_Y^0(x)\equiv-\lambda_Y(x,x)\pmod\Z$. Indeed the correction term reduces to the characteristic square defect, and changing a characteristic lift $c$ on a filling to $c+2z$ with $z$ lifting $\PD(x)$ changes its quarter-square by $c\cdot z+z^2$. The first term is integral since $c$ restricts to zero, and the second is $-\lambda_Y(x,x)$ modulo integers. One can take an integral surgery filling, with surjective restriction in degree two. See~\cite[Section~2.1]{GollaLarson2021} and~\cite[Theorem~1.2, Proposition~4.2 and Theorem~4.3]{OS2003} for the reduction, additivity and orientation reversal.

If $Y$ bounds a smooth rational homology ball, the extending structures form a coset of a metabolizer $M=M^\perp$, and their correction terms vanish~\cite[Lemma~2.4 and Theorem~2.5]{GollaLarson2021}. Conjugation preserves this coset, so it is $M$ itself since $A/M$ has odd order. This argument does not require a spin filling. Therefore $d_Y^0|_M=0$. Primary decomposition gives $(M\cap A_p)^\perp=M\cap A_p$ inside $A_p$. Restricting $(A,-\lambda_Y,d_Y^0)$ to $A_p$ defines $D_p\colon\Theta_\Q^{\mathrm{odd}}\to\WittLift$, since rationally cobordant representatives give a connected sum with reversed second summand bounding a rational ball. By Proposition~\ref{prop:gauss-lift}, $\psi_p=\varphi\circ D_p$ has the asserted parity for $p\equiv3\pmod4$. It kills the image of integral homology spheres because their primary groups vanish. Thus any relation in the indicated quotient gives zero under each $\psi_p$. An odd entry proves infinite order, and a determinant odd modulo two gives independence over $\Z$.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{BKR2026}
R.~{\.I}nan{\c{c}} Baykur, Robion~C. Kirby, and Daniel Ruberman (eds.),
  \emph{K3: A new problem list in low-dimensional topology}, Math. Surveys
  Monogr., vol. 295, Amer. Math. Soc., Providence, RI, 2026.

\bibitem{BZ2003}
Gerhard Burde and Heiner Zieschang, \emph{Knots}, 2 ed., De Gruyter Stud.
  Math., vol.~5, Walter de Gruyter, Berlin, 2003.

\bibitem{CG1978}
A.~J. Casson and C.~McA. Gordon, \emph{On slice knots in dimension three},
  Algebraic and Geometric Topology ({S}tanford, {C}alif., 1976), {P}art 2,
  Proc. Sympos. Pure Math., vol.~32, Amer. Math. Soc., Providence, RI, 1978,
  pp.~39--53.

\bibitem{CG1986}
\bysame, \emph{Cobordism of classical knots}, {\`A} la recherche de la
  topologie perdue (Lucien Guillou and Alexis Marin, eds.), Progr. Math.,
  vol.~62, Birkh{\"a}user, Boston, MA, 1986, pp.~181--199.

\bibitem{Friedl2009}
Stefan Friedl, \emph{Realizations of {S}eifert matrices by hyperbolic knots},
  J. Knot Theory Ramifications \textbf{18} (2009), no.~11, 1471--1474,
  arXiv:0704.3390.

\bibitem{FNOP2024}
Stefan Friedl, Matthias Nagel, Patrick Orson, and Mark Powell, \emph{A survey
  of the foundations of four-manifold theory in the topological category},
  Preprint, arXiv:1910.07372v3, 2024.

\bibitem{Gilmer1983}
Patrick~M. Gilmer, \emph{Slice knots in {$S^3$}}, Quart. J. Math. Oxford Ser.
  (2) \textbf{34} (1983), no.~135, 305--322.

\bibitem{GL2013}
Patrick~M. Gilmer and Charles Livingston, \emph{On surgery curves for genus-one
  slice knots}, Pacific J. Math. \textbf{265} (2013), no.~2, 405--425,
  arXiv:1109.1518.

\bibitem{GollaLarson2021}
Marco Golla and Kyle Larson, \emph{Linear independence in the rational homology
  cobordism group}, J. Inst. Math. Jussieu \textbf{20} (2021), no.~3,
  989--1000, arXiv:1803.07931.

\bibitem{Kearney2014}
M.~Kate Kearney, \emph{The stable concordance genus}, New York J. Math.
  \textbf{20} (2014), 973--987, arXiv:1310.2513.

\bibitem{Kim2005}
Se-Goo Kim, \emph{Polynomial splittings of {C}asson--{G}ordon invariants},
  Math. Proc. Cambridge Philos. Soc. \textbf{138} (2005), no.~1, 59--78,
  arXiv:math/0102112.

\bibitem{Levine1969b}
Jerome Levine, \emph{Invariants of knot cobordism}, Invent. Math. \textbf{8}
  (1969), 98--110.

\bibitem{Levine1969a}
\bysame, \emph{Knot cobordism groups in codimension two}, Comment. Math. Helv.
  \textbf{44} (1969), 229--244.

\bibitem{Livingston2010}
Charles Livingston, \emph{The algebraic concordance order of a knot}, J. Knot
  Theory Ramifications \textbf{19} (2010), no.~12, 1693--1711, arXiv:0806.3068.

\bibitem{LN1999}
Charles Livingston and Swatee Naik, \emph{Obstructing four-torsion in the
  classical knot concordance group}, J. Differential Geom. \textbf{51} (1999),
  no.~1, 1--12, arXiv:math/9802071.

\bibitem{LN2001}
\bysame, \emph{Knot concordance and torsion}, Asian J. Math. \textbf{5} (2001),
  no.~1, 161--167, arXiv:math/9911241.

\bibitem{LN2011}
\bysame, \emph{Stabilizing four-torsion in classical knot concordance},
  Topology Proc. \textbf{37} (2011), 119--128, e-print arXiv:0908.0005.

\bibitem{MilneCFT}
James~S. Milne, \emph{Class field theory}, Version 4.03,
  \url{https://www.jmilne.org/math/CourseNotes/CFT.pdf}, 2020.

\bibitem{Morton1999}
Hugh~R. Morton, \emph{The multivariable {A}lexander polynomial for a closed
  braid}, Low-Dimensional Topology ({F}unchal, 1998), Contemp. Math., vol. 233,
  Amer. Math. Soc., Providence, RI, 1999, arXiv:math/9803138, pp.~167--172.

\bibitem{OS2003}
Peter Ozsv{\'a}th and Zolt{\'a}n Szab{\'o}, \emph{Absolutely graded {F}loer
  homologies and intersection forms for four-manifolds with boundary}, Adv.
  Math. \textbf{173} (2003), no.~2, 179--261, arXiv:math/0110170.

\bibitem{KnotAtlas77}
{The Knot Atlas}, \emph{Knot {$7_7$}: braid representative and polynomial
  data}, \url{https://katlas.org/wiki/7_7}, Four-strand minimum-braid entry
  credited to Thomas Gittings.

\bibitem{Toffoli2022}
Enrico Toffoli, \emph{The {A}tiyah--{P}atodi--{S}inger rho invariant and
  signatures of links}, Proc. Edinb. Math. Soc. (2) \textbf{65} (2022), no.~2,
  404--440, arXiv:2011.00525.

\bibitem{Wall1963}
C.~T.~C. Wall, \emph{Quadratic forms on finite groups, and related topics},
  Topology \textbf{2} (1963), 281--298.

\end{thebibliography}

\end{document}